\documentclass[10pt,letterpaper]{article}
\usepackage{qipreprint}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,enumitem,xcolor,fancyhdr}
\newcommand{\preprinttitle}[1]{%
  \thispagestyle{opening}
  {\raggedright\color{ink}\bfseries\fontsize{17.28}{20}\selectfont #1\par}
  \vspace{7pt}
  {\large Lucas Huff\par}
  {\small\sffamily\color{slate}December 16, 2026\qquad Revised December 21, 2026\par}
  \vspace{11pt}}
\preprintinfo{Universal Superactivation of Gaussian Channels with the Smith--Smolin--Yard Channel}
  {Universal Superactivation of Gaussian Channels}
  {Quantum and private communication with a fixed two-mode Gaussian channel}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newcommand{\N}{\mathcal N}
\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\GG}{\mathcal G}
\newcommand{\T}{^{\mathrm T}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\dyad}[2]{\ket{#1}\!\bra{#2}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\vac}{\ket{0}}
\newcommand{\W}{\mathrm W}

\newcommand{\ee}{\mathrm e}
\newcommand{\ud}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\No}{\mathrm n}

\begin{document}
\preprinttitle{Universal Superactivation of Gaussian Channels\\[1pt]with the Smith--Smolin--Yard Channel}
\begin{abstract}
In 2011 Smith, Smolin and Yard paired a two-mode Gaussian channel
with a link of $50\%$ transmissivity. Each channel has zero quantum
capacity, yet together they can transmit quantum information.
We determine which finite-mode Gaussian partners allow transmission
with that same two-mode channel. At every positive mean photon budget, the product
has positive unassisted quantum capacity if and only if the partner
fails the positive partial transpose (PPT) test. The same criterion
holds for unassisted private capacity.
In particular, we obtain superactivation for additive noise and
amplification, disproving a conjecture of Lim, Takagi, Adesso and Lee.
For these examples every Gaussian input has nonpositive coherent
information, even across arbitrarily many uses. Our construction
uses non-Gaussian superpositions. We also show that every Gaussian
PPT channel has zero unassisted private capacity. For Gaussian PPT
states, the one-way distillable secret key vanishes in either direction,
even with arbitrary local operations.
\end{abstract}

\section{Introduction}\label{sec:main}
Two channels of zero quantum capacity can have positive quantum
capacity together. Smith and Yard discovered this phenomenon,
called \emph{superactivation} \cite{sy}. In their optical example,
Smith, Smolin and Yard \cite{ssy} used a link that loses half the
light and a two-mode channel whose output remains positive under
partial transpose against any reference. Which other channels can
replace the half-loss link while keeping the second channel fixed?

Write $\mathcal S$ for the two-mode channel in Eq.~(1) of
\cite{ssy}. For every finite-mode Gaussian channel $\N$ and every
total mean photon budget $E>0$ per product use, we prove
\[
 \boxed{\quad Q_E(\N\otimes\mathcal S)>0
       \quad\Longleftrightarrow\quad
       \N\text{ is non-PPT}.\quad}
\]
A channel is PPT if transposing its output gives a completely
positive map. When $\N$ has one mode, the condition on the right
means precisely that $\N$ can preserve entanglement with a reference.
When $Q_E(\N)=0$, the displayed equivalence characterizes
superactivation with $\mathcal S$. For a partner already capable of
transmission it makes no assertion about an increase in rate.

Smith, Smolin and Yard also left open whether a Gaussian PPT channel
could transmit private information \cite[p.~5]{ssy}. Theorem~\ref{thm:private}
answers this question in the negative for unassisted communication.
In fact the environment can simulate the transpose of the receiver's
state. This suffices to reproduce the outcome of any measurement
that the receiver uses to read a private message.
For a shared Gaussian PPT state, a related question is whether
public communication can help extract a secret key \cite{nav,navacin}.
Proposition~\ref{prop:key} rules this out when all messages travel
in one direction, whichever party sends them.

\subsection{Why the choice of input matters}
Smith, Smolin and Yard introduced a two-parameter family of
optical circuits containing their example \cite[Figs.~2--3]{ssy}.
Lim and Lee \cite{limlee} used the same PPT helper, up to a change
of coordinates, to increase the quantum capacity of pure-loss and
thermal attenuator channels near half transmission. Lim, Takagi,
Adesso and Lee \cite{lim} found superactivation over a wider range
of thermal attenuators. Their search with Gaussian inputs found
no examples for additive noise or amplification. They conjectured that these two classes could
not exhibit superactivation \cite[Secs.~III--IV]{lim}.
Corollary~\ref{cor:zoo} gives counterexamples in both classes
and answers the finite-energy question in the Quantum Information
and Quantum Computation Open Problem Zoo \cite{zoo}.

In units where the vacuum covariance is the identity, take an
additive-noise channel with $(\tau,y)=(1,1)$ or an amplifier with
$(\tau,y)=(2,2)$. Pair either with the original Smith--Smolin--Yard
channel. Each channel alone has zero quantum capacity, yet either pair
transmits quantum information at every positive mean photon budget.
Corollary~\ref{cor:zoo} gives the full parameter ranges proved here.
The accompanying Lean~4 proofs cover the universal criterion, these
superactivation results and the Gaussian-input obstruction of
Theorem~\ref{thm:no}, including the passage to trace-class oscillator
channels. Appendix~\ref{app:lean} describes the formalization.

For the additive-noise
and amplifier examples here, the coherent
information of every Gaussian input is nonpositive, even for
correlated inputs over many copies (Theorem~\ref{thm:no}).
This explains why our construction
uses coherent superpositions of different excitation levels.
The optical channels themselves stay Gaussian.

\subsection{How the helper works}
A negative direction of the PPT test supplies two orthogonal inputs
and a receiver operator with a large transition between their images.
Normalize the transition amplitude to one. On the first joint output
vector, the operator and its adjoint give squared norms bounded by
$\exp(-a)$ and $\exp(k)$, respectively, with $a,k>0$. A finite-dimensional coding criterion \cite{goel} asks
for their \emph{average} to be less than one. The first bound alone
cannot ensure this.

Group many copies of the inputs and count the groups in the second
state. To each count attach a different displacement of a squeezed
input at the helper. The receiver operator lowers the count by one
up to a controlled error. We choose the displacements and coefficients
so that adjacent terms cancel exactly in the adjoint action.
Taking the adjoint as the next test then improves the ratio $a/k$.
For $\mathcal S$ a factor of $3/2$ per round suffices. Once $a>k$,
one final comparison gives the strict coding inequality.
The two examples in Section~\ref{sec:example} already satisfy $a>k$.

The same proof works for a family $\HH_\kappa$ at every fixed
$\kappa>0$. The number of excitation levels can depend on the partner
and on $\kappa$. No single input or uniform rate is required.

\subsection{Related results}
At the level of states, Vollbrecht and Wolf constructed universal
PPT activators for distillation in finite dimensions \cite{vw}.
Giedke, Duan, Cirac and Zoller proved that a bipartite Gaussian state
is distillable exactly when it is non-PPT \cite{gdc}.
Our problem concerns transmission through a product of channels.
The parties have no classical side channel, and the sender must
prepare the input within the photon budget. A distillation protocol
allowing classical communication does not directly give such a code.

Lercher, Giedke and Wolf showed that a gauge-covariant Gaussian
PPT channel is entanglement breaking \cite{lgw}. In particular a
passive Gaussian dilation of the PPT helper cannot give standard
superactivation. The squeezing needed in the channel realization
and the choice of a non-Gaussian code are distinct issues.

Lim et al.\ also proved that an entanglement-breaking channel cannot
increase the finite-energy coherent information of its partner
\cite[Appendix~B]{lim}. Corollary~\ref{cor:minimum} gives the converse
for a one-mode Gaussian channel paired with our fixed helper. Every
channel outside that obstruction yields positive joint capacity.

Zhu and Wang constructed a fixed qutrit channel that superactivates
every finite-dimensional channel with zero quantum capacity and
positive private capacity \cite{zw}. In our examples \emph{both}
factors have zero private capacity. Products of zero-private-capacity
channels with positive private capacity are known in finite dimensions
\cite{priv,uth}, including examples with fully separable codewords
\cite{ayachi}. Here the same optical pair transmits quantum information.
We distinguish positivity of the product from a strict increase in
capacity when the main channel already has a positive rate.

\subsection{Model and notation}

A product use consumes one use of each channel. The sender and receiver may
use arbitrary local operations, including non-Gaussian operations. There is
no feedback, public discussion, auxiliary communication, preshared key or
shared entanglement. For $n$ uses the total mean photon number of the encoded
input is at most $nE$, counting all input modes of both factors. Vacuum in
unused slots has zero cost. Write $Q_E$ for the supremum of reliable quantum
rates in qubits per use. One may use entanglement transmission of a
maximally entangled pair of Schmidt rank $D_n$, with overlap tending to one
and $\liminf_n n^{-1}\log_2 D_n$ at least the stated rate. Our positive
codes also work on every pure input, with the energy bound for every input.
Write $P_E$ for unassisted private classical capacity in bits per use. The
message is uniform, the decoding error tends to zero, and the joint
message--environment state tends in trace distance to the product of its
marginals. The eavesdropper receives the full complementary channel of all
the physical uses. Local randomness and local ancillary systems stay in
their respective laboratories.

Order all positions before the momenta. We take
$[R_i,R_j]=2\ii J_{ij}$ with
$J=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)$.
Covariances are symmetrized and centered, and the vacuum covariance is $I$.
A Gaussian channel has mean map $r\mapsto Xr+d$ and covariance map
$V\mapsto XVX\T+Y$. The mean offset is undone by a fixed output
displacement. This choice does not affect the input energy or the information
available in the complement. In the centered convention the adjoint acts on
$\W(t)=\exp(\ii t\T R)$ by
\begin{equation}\label{eq:weyl}
 \Phi(\W(t))=\exp(-t\T Yt/2)\,\W(X\T t).
\end{equation}
We use the Gaussian complete positivity criterion, the implementation of
real symplectic transformations, and determination of a Gaussian state by
its first and second moments \cite{caruso,weed}. Put $F=XJ_A X\T$ and
\begin{equation}\label{eq:cp}
 G=Y+\ii(J_B-F),\qquad G'=Y+\ii(-J_B-F).
\end{equation}
Complete positivity means $G\succeq0$. The channel is PPT if composition
with full output transposition in the number basis is completely positive.
This means $G'\succeq0$, since transposition reverses the momenta. One may
equivalently test $\overline{G'}=Y+\ii(J_B+F)$. These statements allow
rectangular or singular $X$ and singular $Y$.

\begin{theorem}[A fixed helper at every strength]\label{thm:fixed}
Fix any $\kappa>0$ and put
\[
 m=\sqrt{1+\kappa^2},\qquad
 R=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 K=\kappa\begin{pmatrix}0&R\\ R&0\end{pmatrix},\quad
 L_B=\kappa^{-1/2}\operatorname{diag}(I_2,R).
\]
Let $\HH=\HH_\kappa$ be the Gaussian channel with two input and two
output modes given by
\[
 X_H=L_B,\qquad Y_H=(m/\kappa)I_4,\qquad d_H=0 .
\]
Then $\HH$ is PPT and $Q_E(\HH)=0$. For every finite-mode Gaussian
channel $\N$ and every $E>0$,
\[
                 Q_E(\N\otimes\HH)>0
               \quad\Longleftrightarrow\quad G'_{\N}\not\succeq0.
\]
The same statements hold with the original Smith--Smolin--Yard
channel $\mathcal S$ in place of $\HH$.
\end{theorem}

\begin{theorem}[Private communication]\label{thm:private}
Every Gaussian PPT channel has zero unassisted private capacity, even
without an energy bound. In particular $P_E(\HH)=0$. For the same $\HH$,
every finite-mode Gaussian $\N$ and every $E>0$,
\[
                 P_E(\N\otimes\HH)>0
               \quad\Longleftrightarrow\quad G'_{\N}\not\succeq0 .
\]
The same statements hold with $\mathcal S$ in place of $\HH$.
\end{theorem}

\begin{corollary}[One-mode criterion and minimum size]\label{cor:minimum}
Suppose $\N$ has one input mode or one output mode. For each $E>0$
the two capacities $Q_E(\N\otimes\HH)$ and $P_E(\N\otimes\HH)$
are positive exactly when $\N$ is not entanglement breaking.
A Gaussian PPT helper universal for either task needs at least two
input and two output modes.
\end{corollary}

\begin{corollary}[Loss, additive noise and amplification]\label{cor:zoo}
Let $\GG_{\tau,y}$ have gain $X=\sqrt\tau I_2$, noise $Y=yI_2$ and zero
displacement. Suppose
\begin{equation}\label{eq:strip}
       \tau>0,\qquad \max\{\tau,1-\tau\}\le y<1+\tau .
\end{equation}
Then $\GG_{\tau,y}$ and $\HH$ each have zero quantum and private
capacities. Together they have strictly positive quantum and private
capacities at every $E>0$.
\end{corollary}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Channel & Power gain $\tau$ & Noise $y$ in \eqref{eq:strip}\\
\midrule
Pure loss & $0<\tau\le1/2$ & $1-\tau$\\
Thermal attenuation & $0<\tau<1$ & $\max\{\tau,1-\tau\}\le y<1+\tau$\\
Additive displacement & $\tau=1$ & $1\le y<2$\\
Amplification & $\tau>1$ & $\tau\le y<1+\tau$\\
\bottomrule
\end{tabular}
\end{center}
In the convention with vacuum variance $1/2$, additive displacement
has standard deviation $1/\sqrt2\le\sigma<1$ per quadrature.
At $y=1+\tau$ and above, the product is PPT and both capacities vanish.
Below the lower boundary in \eqref{eq:strip}, the product still has
positive capacities whenever the channel is physical. We make no
classification of the individual capacities there.

For pure loss at transmissivity $0<\eta\le1/2$, the original
Smith--Smolin--Yard channel gives the explicit bound
\[
 \sup_{0<E<\infty}Q_E(\mathcal L_\eta\otimes\mathcal S)
 >\frac{\exp[-1-3/(2\eta)+\eta/2]}{\ln 2}.
\]
Here $\mathcal L_\eta=\GG_{\eta,1-\eta}$. At transmissivities
$50\%$, $10\%$ and $1\%$, the right side is approximately $0.034$,
$1.7\times10^{-7}$ and $3.8\times10^{-66}$ qubits per product use,
respectively. The energy required may depend on $\eta$. We obtain
positivity at every positive budget, but no explicit rate for
additive noise or amplification.

Lim et al.\ asked whether activation persists as the transmissivity
approaches zero \cite[Sec.~III]{lim}. For pure loss,
Appendix~\ref{app:loss} gives a finite-energy Gaussian input with
positive coherent information at each $0<\eta\le1/2$.
At $\eta=0$ the link replaces every input by vacuum, so both joint
capacities vanish.

\subsection{Which channel is fixed?}\label{sec:ssy}
Use interleaved coordinates $(q_1,p_1,q_2,p_2)$ for a moment.
At $\kappa=1$ the gain of $\HH_1$ maps them to
$(q_1,p_2,q_2,-p_1)$. Put $P_\pi=\operatorname{diag}(-1,-1,1,1)$.
The gain and noise after the input phase shift $P_\pi$ are
\[
 X_{\HH_1} P_\pi=
 \begin{pmatrix}
 -1&0&0&0\\0&0&0&1\\0&0&1&0\\0&1&0&0
 \end{pmatrix},\qquad Y_{\HH_1}=\sqrt2 I_4.
\]
These are exactly the matrices of $\mathcal S$ in
\cite[Eq.~(1)]{ssy}. In the convention of \cite[Table~1]{ssy}
the quadratures have commutator $\ii J$ and the covariance uses the
sum of the two centered products. Scaling the quadratures by $\sqrt2$
and taking half that sum yields our convention. The vacuum covariance
is $I$ in both descriptions, the gain and noise matrices are unchanged,
and the photon observable is the same. A phase shift by $\pi$ on
the first mode preserves
the photon number, so the correspondence works at the \emph{same}
energy budget in both directions. In fact for any partner $\N$,
\[
 (Q_E,P_E)(\N\otimes\mathcal S)
   =(Q_E,P_E)(\N\otimes\HH_1).
\]
Apply the phase on each helper input inside the encoder. It is its
own inverse, it preserves total number even on correlated inputs,
and the environments of the resulting identical channels agree up
to a dilation isometry.

Smith, Smolin and Yard identified the parameters
$a=\sqrt2+\sqrt3$ and $b=(1+\sqrt3)/\sqrt2$ of their optical
circuit and gave the symplectic equivalence to $\mathcal S$
\cite[Figs.~2, 3 and 5]{ssy}. We give the matrices in the conventions
of Lim et al.\ \cite[Eq.~(A.6)]{lim} to track the input energy.
At these parameters
$a-a^{-1}=2\sqrt2$, $a+a^{-1}=2\sqrt3$,
$b-b^{-1}=\sqrt2$ and $b+b^{-1}=\sqrt6$.
Returning to positions first, the environment-to-receiver blocks in
their dilation are
$Z_{q,p}=\left(\begin{smallmatrix}\sqrt2&0\\\mp1&-1\end{smallmatrix}\right)$.
The gains and vacuum noises $Y_{q,p}=Z_{q,p}Z_{q,p}\T$ are
\[
 X_q=\begin{pmatrix}\sqrt2&1\\-1&0\end{pmatrix},\quad
 X_p=\begin{pmatrix}-\sqrt2&1\\-1&0\end{pmatrix},\qquad
 Y_{q,p}=\begin{pmatrix}2&\mp\sqrt2\\\mp\sqrt2&2\end{pmatrix}.
\]
Here the upper sign is for positions. For an invertible $A$ let
$S(A)=\operatorname{diag}(A,A^{-\mathrm T})$. Apply $S(U)$ at the
input and $S(G_0)$ at the output, where
\[
 G_0=2^{-1/4}\begin{pmatrix}1&0\\1&\sqrt2\end{pmatrix},
 \qquad U=(G_0 X_q)^{-1}.
\]
Multiplication gives position gain $I$, momentum gain $R$ and noise
$\sqrt2 I_4$, hence $\HH_1$. These symplectic changes may use squeezing.
They preserve finiteness of the energy. To meet any smaller positive
average budget, use the transformed code in a fixed positive fraction
of slots and send vacuum in the others, as in Lemma~\ref{lem:cut}.
This identifies a channel in the family without assuming that the
inputs of \cite[Eq.~(A.8)]{lim} realize the code.

\section{Obstructions and applications}\label{sec:zero}

\subsection{PPT and entanglement transmission}
Before the canonical change $L_B$, the helper has gain $I$, noise $mI$ and
output commutator matrix $K$. Indeed $L_B K L_B\T=J$. The real matrices
$K\pm J$ are antisymmetric with square $-m^2 I$. The two Hermitian noise
tests have eigenvalues among $0,2m$, proving complete positivity and PPT.
A tensor product of PPT channels is PPT, since the full output transpose
acts as the separate transposes. This also applies to powers. If a decoding
map is $\mathcal D$, its conjugate
$\mathrm T\circ\mathcal D\circ\mathrm T$ is completely positive by
conjugating its Kraus operators. Consequently every encoded and decoded
state $\rho$ of a finite reference and receiver is PPT, even for correlated
inputs. For $\Omega_D=D^{-1/2}\sum_{j=1}^D\ket{j,j}$,
\[
 \ip{\Omega_D}{\rho\Omega_D}
 =\tr\!\left[\rho^{\mathrm T_B}\,\mathrm{swap}/D\right]\le1/D.
\]
This proves all the PPT quantum obstructions independently of private
communication.

\subsection{Why the private obstruction holds for Gaussian channels}
Navascu\'es et al.\ \cite{nav} asked whether one can extract secret
bits from Gaussian PPT states. Navascu\'es and Ac\'in \cite{navacin}
ruled this out for a family of Gaussian key distillation protocols.
For unassisted private transmission, the sender chooses the inputs
and the eavesdropper holds the complementary output. We show that
the eavesdropper can match any receiver measurement, even for
non-Gaussian codes.

Suppose $G,G'\succeq0$.
Complex conjugation gives $G,G'\preceq 2Y$. A vector in $\ker Y$ lies in
both kernels, and subtraction gives $2\ii J_B v=0$. Since $J_B$ is
invertible, $Y$ is positive definite. The zero-output case is immediate.
In particular a singular noise matrix cannot cause an inverse-domain
problem in this part of the proof.

Put $Z=GY^{-1}G'/2$. The block matrix
\begin{equation}\label{eq:joint}
 \begin{pmatrix}G&Z\\Z^\dagger&G'\end{pmatrix}
 =\tfrac12\binom{G}{G'}Y^{-1}\begin{pmatrix}G&G'\end{pmatrix}
  +\operatorname{diag}\bigl(G-GY^{-1}G/2,\ G'-G'Y^{-1}G'/2\bigr)
 \succeq0 .
\end{equation}
For the diagonal remainders, conjugate by $Y^{-1/2}$ and use
$0\preceq A\preceq 2I\Rightarrow A^2\preceq2A$. Expanding the product
gives $\operatorname{Im}Z=-F$ entrywise. Equation~\eqref{eq:joint} is
therefore the complete positivity matrix of a Gaussian channel with stacked
gains $X,X$, local noises $Y$, noise cross block $\operatorname{Re}Z$, and
commutator matrices $J_B,-J_B$. Reversing the second set of momenta makes
both outputs canonical. Their marginals are the original and the transposed
channels on \emph{all} inputs, by \eqref{eq:weyl}.

Dilate the joint channel to an isometry. Regarding its other output and
ancilla as the environment of the first marginal, Stinespring uniqueness
gives this environment by isometrically embedding a minimal complement.
Any other complement contains that minimal complement isometrically as
well. Invert the latter embedding on its range, sending the unused part to
a fixed state, then embed and discard the ancilla. This constructs a
trace-preserving simulator \cite{compat}. This property is called
\emph{conjugate antidegradability} \cite{bradler} or
\emph{transpose antidegradability} \cite{uth,hirche}.
The simulation also appears in finite-dimensional constructions
\cite{priv,uth}. Here the joint Gaussian extension in
\eqref{eq:joint} supplies the simulator for the whole Gaussian PPT
class. In finite dimensions bound entangled states can yield secret
key \cite{key}, even with one-way communication \cite{onekey}.
Smith and Yard use a PPT channel with positive private capacity
\cite{sy}. The Gaussian hypothesis is therefore substantive.

Tensor the simulator across all uses. If Bob's decoder followed by a guess
induces a collective POVM $\{M_j\}$, Eve can use $\{M_j\T\}$ on her
simulated state. These are full transposes, so positivity and normalization
are preserved. Her guessing probability equals Bob's, even with a
randomized encoder. Trace-distance secrecy with error $\delta$ bounds
her guessing probability for $D$ messages by $D^{-1}+\delta$. As the
error and $\delta$ tend to zero, this forces $D=1$ eventually.

Conversely, purify an entanglement transmission experiment of overlap
$1-\epsilon$ with $\Omega_D$. Project its purification onto $\Omega_D$
and normalize the residual ancillary vector. The purified state is within
trace distance $\sqrt{\epsilon}$ of a product of $\Omega_D$ with that
ancillary vector. Measuring in matched bases gives reliable uniform bits
up to this error, with secrecy error at most $2\sqrt\epsilon$ against the
actual environmental marginal by the triangle inequality. Measuring the
reference first gives a valid private encoder and the same average input.
This proves the positive private implication once Theorem~\ref{thm:fixed}
is proved.

\paragraph{Secret key from a shared state.}
For a state, the relevant extension has to preserve correlations
with the sender. An ordinary symmetric extension on the receiver's
side precludes one-way key distillation \cite{myhr}. Such an
extension need not exist for Gaussian PPT states, as the
Werner--Wolf example \cite{ww} shows \cite[Eq.~(S42), Prop.~8]{extend}. We use a second
marginal with a partial transpose instead. Bounds for Gaussian
local operations \cite{lami} address a different restriction.

\begin{proposition}[One-way secret key]\label{prop:key}
Let $\rho_{AB}$ be a finite-mode bipartite Gaussian PPT state.
Give the parties $n$ independent copies and Eve any purification
of the block. Allow arbitrary local operations, including collective
non-Gaussian operations, and public communication in one direction,
with no further shared resource beyond independent public coins. In either
direction the one-way distillable secret key is zero. More precisely,
for a sender's key $K$ with fixed alphabet size $d\ge1$,
\[
       \Pr\{\text{receiver agrees with }K\}
          = 1-\epsilon \le d^{-1}+\delta ,
  \qquad
       \delta=\tfrac12\norm{\rho_{KET}-\pi_d\otimes\rho_{ET}}_1 .
\]
Here $\pi_d$ is uniform and $\rho_{ET}$ is the actual joint state of
Eve and the entire public transcript. The errors are unconditional.
For general measurable transcripts we use the integrated trace norm
of Appendix~\ref{app:dictionary}.
\end{proposition}

\begin{proof}
Take Alice as sender. We construct a Gaussian extension on $ABB'$
with marginals $\rho_{AB}$ and $\rho_{AB}^{\mathrm T_B}$ on $AB$
and $AB'$, respectively. Local displacements reduce the problem
to centered states.

Write $A,C,B$ for the covariance blocks, $C$ upper right. Put
$H=A+\ii J_A$. Physicality and
the PPT condition give \cite{ww}
\[
  \begin{pmatrix}H&C\\ C\T&B\pm\ii J_B\end{pmatrix}\succeq0 .
\]
For $x\in\ker H$, positivity forces $(x,0)$ into both kernels.
Thus $\ker H\subseteq\ker C\T$ and $\operatorname{ran}C\subseteq
\operatorname{ran}H$. With the Moore--Penrose inverse $H^+$ set
\[
 D=C\T H^+ C,\qquad Y=B-\operatorname{Re}D,\qquad
 G_\pm=B\pm\ii J_B-D .
\]
Completing the square using $HH^+C=C$ gives $G_\pm\succeq0$.
Both have real part $Y$. As above, $0\preceq G_\pm\preceq 2Y$
and $G_+-G_-=2\ii J_B$, so $Y$ is positive definite.

Set $Z=G_+Y^{-1}G_-/2$ and $W=D+Z$. Expansion gives
$\operatorname{Im}Z=(\operatorname{Im}G_++\operatorname{Im}G_-)/2
=-\operatorname{Im}D$, so $W$ is real. It need not be symmetric. Now
\[
  \begin{pmatrix}
   H&C&C\\
   C\T&B+\ii J_B&W\\
   C\T&W\T&B-\ii J_B
  \end{pmatrix}\succeq0 .
\]
Indeed, eliminating $H$ leaves the positive block in
\eqref{eq:joint} with $G_+,G_-$ in place of $G,G'$.
This is the uncertainty inequality with the opposite commutator
on $B'$. Reversing the momenta there restores canonical coordinates
and gives the claimed second marginal. For nonzero means, restore
the original displacements on $A,B$ and the conjugate displacement
on $B'$. Omit empty mode blocks.

Tensor this extension $n$ times and purify it, using an extra system
$L$. Across the cut $A^nB^n$ versus the rest, expand both purifications
in the same eigenbasis of $\rho_{AB}^{\otimes n}$. Matching the Schmidt
vectors for positive eigenvalues gives a partial isometry
$U:E\to (B')^n L$ with $U^\dagger U$ the support projection of $\rho_E$.
For any fixed state $\sigma$ on $(B')^n$, the channel
\[
 \tau\longmapsto\tr_L(U\tau U^\dagger)
       +\tr[(I-U^\dagger U)\tau]\,\sigma
\]
acts on Eve alone. Its first term produces the desired extension.
The second term vanishes on the given purification and makes the map
trace preserving on all inputs.

Since Bob sends nothing, his operations commute past Alice's along
each public history. Alice's instrument reduces to a POVM with effects
$F_k(S)$ for key $k$ and transcript in a measurable set $S$. Bob uses
a POVM $\{M_{j|t}\}_j$ on the whole block, depending measurably on
the transcript $t$. Absorb local randomness into the measurements and let
Alice announce any public coins. Eve uses $\{M_{j|t}\T\}_j$ on
her simulated output. Full transpose preserves positivity and
normalization. For each fixed effect $N$,
\[
 \tr\!\left[(F_k(S)\otimes N\T)
             (\rho_{AB}^{\mathrm T_B})^{\otimes n}\right]
  =\tr\!\left[(F_k(S)\otimes N)\rho_{AB}^{\otimes n}\right].
\]
On finite number sections this is the matrix transpose identity.
The compressions of the two states converge in trace norm. Thus the two
subnormalized receiver states are transposes as measures. Their
densities are transposes off one common null set, by testing countably
many matrix entries (Appendix~\ref{app:dictionary}). We can now use
$N=M_{j|t}$ at each such $t$. All joint probabilities of key,
transcript event and guess agree.

Eve's success is therefore $1-\epsilon$. On the ideal state it is
$1/d$, since her POVM sums to the identity for every $t$. Testing
agreement gives the inequality, without assuming $K$ uniform.
If $d\ge2$, then $\epsilon+\delta\ge1/2$. Vanishing errors force
$d=1$ eventually, and the singleton key attains rate zero. Exchanging
the parties works because the two partial transposes differ by a full
transpose. The argument does not cover interactive public discussion
or conditioning on hidden success.
\end{proof}

\subsection{Why two modes are necessary}\label{sec:minimum}
The two-mode lower bound was already noted by Smith, Smolin and
Yard \cite{ssy} and by Lim et al.\ \cite[Sec.~II]{lim}. We give
the argument for unequal numbers of input and output modes and
show that this minimum suffices for a universal helper.

A channel is entanglement breaking if acting on one part of any
bipartite state leaves a separable state. Such a channel is PPT.
Conversely, suppose a Gaussian PPT channel has one input or one
output mode. Feed it one half of a product of two-mode squeezed vacua,
one pair per input mode, with fixed nonzero finite squeezing. The
reference and output are in a Gaussian PPT state. One side has just
one mode, so the state is separable by Werner and Wolf \cite{ww}.

To pass from this statement to the channel, expand the input
purification as $\sum_j\sqrt{p_j}\ket{j,j}$ in the number basis.
Every $p_j$ is positive. On any finite number section of the reference,
filter by the diagonal entries $p_j^{-1/2}$, scaled by a common constant
to make a contraction. Conditional on this mathematical filter, the
normalized state is the Choi state of the channel restricted to that
section. It remains separable. Every pure input on that section with
a reference is obtained from a maximally entangled vector by a local
linear map on the reference, up to normalization. Convexity and
trace-norm approximation by increasing sections now give separability
for arbitrary inputs. This proves the one-mode criterion.

An entanglement-breaking channel has a measure-and-prepare
representation, possibly with a continuous outcome space \cite{hsw}.
Preparing two copies of the state specified by each outcome gives an
extension with identical marginals. Tensoring this extension with the
corresponding extension of $\GG_{1,1}$ constructed below would leave
the pair with zero quantum and private capacities. Yet $\GG_{1,1}$ is non-PPT.
This rules out a universal Gaussian PPT helper with only one mode on
either side and proves Corollary~\ref{cor:minimum}.

\paragraph{A covariance proof.}
Here is a second proof that gives the noise decomposition used below.
For an alternating form $A$ say that a real symmetric form $D$ covers
$A$ if $D+\ii A\succeq0$, or equivalently
$D(x,x)+D(y,y)\ge2A(x,y)$ for every real $x,y$.
The Gaussian entanglement-breaking criterion
\cite[Thm.~2]{holevo} asks for $Y=D+S$, with $D$ covering $J_B$
and $S$ covering $F$. In that reference the noise is $\alpha=Y/2$.
Such a split implies both tests in \eqref{eq:cp} by conjugation and
addition. We derive the converse when one side has at most one mode.

Write $A,B$ for the forms $J_B,F$ in either order, choosing $B$
of rank at most two. This is possible because $F$ factors through
the input. Testing \eqref{eq:cp} and their conjugates gives
\[
 Y(x,x)+Y(y,y)\ge 2|A(x,y)|+2|B(x,y)|.
\]
For $B=0$ the split is immediate. Otherwise let $H$ be the symmetric
form on pairs with
$H[(x,y)]=Y(x,x)+Y(y,y)-2A(x,y)$, where brackets denote the
quadratic form. It is positive semidefinite and invariant under
$\sigma(x,y)=(-y,x)$. Put $K_0=\ker B\oplus\ker B$. Choose $u(x)$
linearly so that $(x,0)-u(x)\in K_0$ and $u(x)$ is $H$-orthogonal
to $K_0$. Indeed project onto the image of $K_0$ in the quotient
by the radical of $H$, lift the projection linearly into $K_0$
and subtract it. As $\sigma$ preserves $K_0$, the vector
$u(x)+\sigma u(y)$ minimizes $H$ in $(x,y)+K_0$. Thus
\[
 2|B(x,y)|\le R(x,x)+R(y,y)+2T(x,y)\le H[(x,y)],
\]
where $R(x,y)=H(u(x),u(y))$ and $T(x,y)=H(u(x),\sigma u(y))$.
The latter form is alternating and annihilates $\ker B$, so it is
$tB$ for some real $t$ on the two-dimensional quotient. Interchanging
$x,y$ in the lower bound gives
$R(x,x)+R(y,y)\ge2(1+|t|)|B(x,y)|$.
Consequently $S_0=R/(1+|t|)$ covers $B$, and
\[
 S_0(x,x)+S_0(y,y)
 \le R(x,x)+R(y,y)-2|tB(x,y)| \le H[(x,y)] .
\]
Hence $Y-S_0$ covers $A$. This proof also covers singular forms.
With $D,S$ ordered as in the criterion, one can broadcast directly.
Use marginal noises $D+S$ and cross noise $S$. The joint positivity
test is the sum of two copies of $D+\ii J_B$ on the diagonal and the
pullback of $S-\ii F$ by $(x,y)\mapsto x+y$.

\subsection{Superactivation for loss, noise and gain}\label{sec:strip}
The zero-capacity region used here is known. For antidegradability
of attenuators see \cite{cg} and the discussion of Fig.~2 in
\cite{lim}. The full two-output extension criterion follows by
setting the extension number to two in \cite[Eq.~(S55)]{extend}.
We include a direct realization to make both individual zero
capacities explicit.

For $\GG_{\tau,y}$, $F=\tau J$ and the minimum eigenvalues of $G,G'$
are $y-|1-\tau|$ and $y-(1+\tau)$, respectively. Throughout
\eqref{eq:strip} the first is nonnegative and the second strictly
negative. To prove that the channel alone has zero capacity we
construct a joint channel with two identical marginals.

First apply a quantum-limited channel of power gain $2\tau$ and noise
$|1-2\tau|I_2$. Use an attenuator for $2\tau<1$, the identity for
$2\tau=1$, and an amplifier for $2\tau>1$. Split its output equally
with vacuum, correcting a possible sign on one arm by a phase rotation.
The gain on each arm is $\sqrt\tau I_2$, and the noise is
\[
       \frac{|1-2\tau|+1}{2}I_2=\max\{\tau,1-\tau\}I_2 .
\]
Add the remaining nonnegative noise independently to the two arms.
The marginal channels agree on all inputs by \eqref{eq:weyl}. The
extension lets the environment simulate the receiver exactly. Thus
both individual capacities of $\GG_{\tau,y}$ vanish. Theorems
\ref{thm:fixed} and \ref{thm:private} give the product conclusion.

When $\tau=1$, rescaling from vacuum variance $1/2$ to $1$ doubles
the displacement variance, giving $y=2\sigma^2$. At $\tau=2$ the
choice $y=2$ is above the complete positivity minimum $1$ and below
the PPT threshold $3$. In the interleaved order $(q_1,p_1,q_2,p_2)$
of \cite{zoo} the helper gain sends these coordinates to
$\kappa^{-1/2}(q_1,p_2,q_2,-p_1)$. The permutation conjugates both positivity
tests by an orthogonal matrix. Thus $(1,1)$ and $(2,2)$ supply the
two types of examples requested there. Each factor has zero capacity
even after taking the supremum over finite budgets, whereas the joint
capacity is positive at each positive budget.

\section{A finite experiment and a coding theorem}\label{sec:finite}

All inner products are conjugate-linear in their first argument. If
$V:A\to B\otimes E'$ is an isometry we suppress $I_{E'}$ on receiver
operators. A bounded test operator need not itself be a physical channel.
It will enter the proof of existence of a code.

\paragraph{Finite coding input.}
For a finite trace-preserving Kraus family $K_i$ on nonzero input space,
let $\Phi(T)=\sum_i K_i^\dagger T K_i$. The variance criterion
\cite{goel} says that failure, for some complex matrix $T$, of
\begin{equation}\label{eq:variance}
   \Phi(T)^\dagger\Phi(T)\preceq
       \Phi((T^\dagger T+TT^\dagger)/2)
\end{equation}
is sufficient for positive unassisted quantum capacity.
The supplement includes a Lean proof of this finite-dimensional
criterion (Appendix~\ref{app:lean}). More precisely, there is a number
$s>0$ such that for every $\epsilon>0$ and every sufficiently large $j$
there are local trace-preserving Kraus encoders and decoders on $j$ letters,
$\log_2 D\ge sj$, with overlap at least $1-\epsilon$ on every unit input.
The coding length $j$ is distinct from the physical block used to make
the finite channel.

\begin{lemma}[Strict test and energy]\label{lem:cut}
Suppose that on a finite block of $b\ge1$ product uses there are
finite-energy input vectors $u,w$ with $\norm w=1$, joint images
$\Xi=Vu$, $Y_*=Vw$, and a bounded receiver operator $\OO$ satisfying
\begin{equation}\label{eq:strict}
      \norm{\OO\Xi}^2+\norm{\OO^\dagger\Xi}^2
          < 2|\ip{Y_*}{\OO\Xi}|^2 .
\end{equation}
Then $Q_E>0$ for every $E>0$. Neither normalization of $u$ nor
orthogonality of $w$ to $u$ is required.
\end{lemma}
\begin{proof}
First assume finite alphabets. In receiver--environment coefficient
matrices a column of $Vu$ is $K_i u$. Thus
\[
 \ip{Vw}{\OO Vu}=\ip w{\Phi(\OO)u},\qquad
 \norm{\OO Vu}^2=\ip u{\Phi(\OO^\dagger\OO)u},
\]
and the adjoint gives the opposite order in the second identity.
Cauchy--Schwarz bounds the absolute square of the first expression by
$\norm{\Phi(\OO)u}^2$. The deficit in \eqref{eq:variance} has strictly
negative expectation on $u$. In particular $u\ne0$.

In the separable case include the input span $S=\operatorname{span}\{u,w\}$
isometrically. On the receiver let $P_L$ project onto total photon number
at most $L$. Use the \emph{channel}
\begin{equation}\label{eq:flag}
   \rho\longmapsto P_L\rho P_L\ \oplus\
       \tr((I-P_L)\rho)\dyad{\perp}{\perp}.
\end{equation}
The success Kraus operator is the partial identity onto the retained
space. The other Kraus operators send an orthonormal basis of its
orthogonal complement to the flag, one vector per Kraus operator. The
adjoint of this channel sends $A\oplus0$ to $P_L A P_L$. For
$T_L=P_L\OO P_L\oplus0$, the adjoint sends $T_L^\dagger T_L$ to
$P_L\OO^\dagger P_L\OO P_L$, and $T_LT_L^\dagger$ to the reverse product.
Thus both squared norms in the finite test are the squared norms of
the compressed operators acting on the original joint vector.

Write $P=P_L\otimes I$. For every joint vector $\xi$,
\[
 \norm{P\OO P\xi-\OO\xi}
 \le \norm{\OO}\norm{(I-P)\xi}+\norm{(I-P)\OO\xi}\longrightarrow0 .
\]
Here $P\to I$ strongly by density of finite sums of elementary tensors
and uniform boundedness. Apply the same estimate to $\OO^\dagger$.
Consequently strictness survives for a finite $L$. A positive Choi matrix
on the finite input and retained receiver plus flag has rank at most
their dimension product. Factoring it gives a finite Kraus family even if
the original environment was infinite. We may apply the finite coding
theorem.

Let $\No$ denote total input number on the $b$ uses. On the finite span $S$
its form is bounded by $M I_S$ with
$M=\sum_\alpha\norm{\No^{1/2}s_\alpha}^2$ in any orthonormal basis of $S$,
by Cauchy--Schwarz. For a correlated state on $S^{\otimes j}$ the expectation
in each position depends only on its reduced density matrix, hence is at
most $M$. The physical implementation composes the encoder with the
inclusions and composes the receiver maps \eqref{eq:flag} with the decoder.
The composite is exact also on off-diagonal input matrix units and in the
presence of a reference. The projections are part of the channel to which
the coding theorem is applied. No decoder commutation or projection of a
previously constructed product code is assumed.

For clarity about fidelity, let $\Psi$ be the adjoint of the effective
decoded channel on dimension $D$, and $E_{ji}=\dyad j i$. With the above
worst-vector guarantee the terms
$\operatorname{Re}[\Psi(E_{ji})]_{ji}$ are at least $1-2\epsilon$ for
$i\ne j$. Indeed sum the four tests on
$(\ket i+z\ket j)/\sqrt2$, $z=1,-1,\ii,-\ii$. The sum equals the $ii$
and $jj$ entries of $\Psi(E_{ii}+E_{jj})$ together with twice this real
part. The two diagonal entries are at most one by unitality. Basis inputs
give at least $1-\epsilon$ for $i=j$. Averaging all $D^2$ terms is exactly
the entanglement fidelity for $I/D$, so $F_e\ge 1-2\epsilon$, independently
of $D$. The familiar average fidelity formula gives an alternative
\cite{nielsen}.

Fix an integer $B\ge b$ with $BE\ge M$. At physical length $n$ take
$j=\lfloor n/B\rfloor$ active blocks and fill the remaining slots with
vacuum, tracing out the corresponding outputs. Then $jb\le n$,
$jM\le nE$, and any $0<r<s/B$ works for all large $n$ since $rn\le sj$.
The same argument covers a finite input space larger than $S$ as soon
as its number form has a finite bound.
\end{proof}

\section{A comparison from the Gaussian test}\label{sec:seed}

Call $a,k>0$ \emph{attainable} if a finite block of uses of the two
channels, with finite-energy input span and optional local receiver
processing, has orthonormal joint images $U,W$ of inputs $u,w$ and a
bounded receiver operator $T_0$ such that
\begin{equation}\label{eq:pair}
 \ip U{T_0U}=0,\qquad \ip U{T_0W}=1,\qquad
 \norm{T_0U}^2\le\ee^{-a},\qquad \norm{T_0^\dagger U}^2\le\ee^k .
\end{equation}
An unused factor is filled with vacuum and ignored. All finite local
processing can be included in an isometric description by keeping its
discarded systems in the environment. These comparisons need not give a
capacity witness individually.

\subsection{The starting sign and domains}
For $R=(q_1,\ldots,q_s,p_1,\ldots,p_s)$ let
$q_j=a_j+a_j^\dagger$, $p_j=(a_j-a_j^\dagger)/\ii$ in the number
basis. Then $[q_j,p_l]=2\ii\delta_{jl}$, and
$\bra0 R_i R_j\vac=(I+\ii J)_{ij}$. Suppose $G'$ fails the positive
semidefinite test. Take a strictly negative direction $f$ of
$\overline{G'}$ and put $A=\sum f_jR_{B,j}$. On input vacuum $u$,
$U=Vu$, one has
\begin{align}
 \norm{AU}^2 &= f^\dagger(XX\T+Y+\ii J_B)f,\nonumber\\
 \norm{\Phi(A)^\dagger u}^2 &= f^\dagger X(I-\ii J_A)X\T f .\label{eq:seed}
\end{align}
The mean formula holds on each finite number span by differentiation of
\eqref{eq:weyl} and polarization. In the second line it represents the
functional $v\mapsto\ip U{A Vv}$ there by the vacuum adjoint of the input
linear form with coefficients $X\T f$. Its vector belongs to the
one-excitation sector. The reversed product explains the minus sign.
The difference is $f^\dagger\overline{G'}f<0$. Normalize this nonzero
vector as $w$. Then $w\perp u$ and
$|\ip U{A Vw}|^2>\norm{AU}^2$.

No unbounded operator needs to be in the domain of an adjoint on bounded
operators. The two inputs have finite second moments, so their images
have finite receiver number expectation by the covariance rule. For
$\xi=U,Vw$ the tail $(I-P_L)\xi$ tends to zero in the graph norm of
$(I+\No_B)^{1/2}$ by summability of its weighted number probabilities.
This norm controls all the ladder operators, since
$\norm{a_j\xi}^2=\ip\xi{\No_j\xi}$ in form notation and
$\norm{a_j^\dagger\xi}^2=\norm{a_j\xi}^2+\norm\xi^2$.
Consequently $P_L A P_L\xi\to A\xi$ by separating input and output tails.
For a large finite cutoff subtract the vacuum-output expectation, which
tends to zero. This decreases the forward norm and preserves the
transition to the orthogonal word. Divide by its nonzero amplitude.
Then \eqref{eq:pair} holds for some $a,k>0$. No inverse of $X$ or $Y$
was used.

\subsection{Two examples needing no iteration}\label{sec:example}
For the additive channel $(\tau,y)=(1,1)$ take input vacuum and a
single photon. Write $b_{\rm out}=(q_B+\ii p_B)/2$ for the receiver
annihilation operator. With $U=V\ket0$, $W=V\ket1$,
the mean map gives $\ip U{b_{\rm out} W}=1$ and
$\ip U{b_{\rm out} U}=0$. The output on vacuum has covariance $2I_2$,
hence mean photon number $1/2$. The two squared norms are
\[
      \norm{b_{\rm out}U}^2=\tfrac12,\qquad
      \norm{b_{\rm out}^\dagger U}^2=\tfrac32 .
\]
Their average is exactly one. The original comparison therefore does
not by itself give the strict inequality of Lemma~\ref{lem:cut}.
What matters is that their product is $3/4<1$.

More generally use $b_{\rm out}/\sqrt\tau$ for $\GG_{\tau,y}$.
The transition is one, and the two squared norms are
\[
  c_+=\frac{\tau+y-1}{2\tau},\qquad c_-=\frac{\tau+y+1}{2\tau}.
\]
Thus the limiting choices $a=-\ln c_+$ and $k=\ln c_-$ are
$\ln 2,\ln(3/2)$ for $(1,1)$ and $\ln(4/3),\ln(5/4)$ for $(2,2)$.
In each case $a>k>0$. The number cutoffs just proved converge for
the test and its adjoint. Choose $k_1,a_1$ strictly between the
limiting exponents with $k<k_1<a_1<a$. After centering and rescaling,
a sufficiently large finite cutoff gives \eqref{eq:pair} with
$a_1,k_1$. For every $0<\kappa\le1$ this gives $a_1>\kappa^2 k_1$.
In particular for the original Smith--Smolin--Yard channel both
examples can use Sections~\ref{sec:group}--\ref{sec:filter}
and pass directly to Section~\ref{sec:last}.

\subsection{A bounded construction with a finite readout}\label{sec:control}
For a finite matrix proof put $M=X\T$, $J(v,w)=v\T Jw$,
$Y(v,w)=v\T Yw$ and $[a]=\W(a)\vac$.
The Weyl law
\mbox{$\W(x)\W(y)=\ee^{-\ii J(x,y)}\W(x+y)$} follows by exponentiating
the scalar commutator, or by direct translation and modulation in
position space. Thus
\begin{align}
 \ip{[a]}{\Phi(\W(x)^\dagger\W(y))[b]}
 &=\exp\left[-\tfrac12\{Y(t,t)+|Mt+b-a|^2\}\right]\nonumber\\
 &\quad{}\cdot\exp\left[\ii\{J_B(x,y)+J_A(a,b)+J_A(a+b,Mt)\}\right],
 \qquad t=y-x. \label{eq:kernel}
\end{align}
For a finite list $x_j$ prepare a receiver register uniformly over its
labels, perform $\W(x_j)$ controlled by the register and discard the old
output. On any finite orthonormal combinations of $[a]$ the new adjoint
on $\dyad j l$ is given by \eqref{eq:kernel} divided by the register
size. Complete positivity can also be read from the kernel. Up to
diagonal factors the entries are the exponentials of the Gram form of
$a+Mx$ for $I+\ii J_A$, plus the noise form $G$ on $x$. Entrywise
exponentiation preserves positivity by the Schur product theorem and
the exponential series. The diagonal blocks give trace preservation.
Swapping the register labels replaces $J_B$ by $-J_B$ and uses controls
$-x_j$. This gives the finite PPT test when $G'\succeq0$.

Take $v_1,v_2$ to be the real and imaginary parts of $f$, and
$c=(1,\ii)$. Put $x_j=t v_j$ for $t>0$,
$\mu_j=\exp[-(Y(x_j,x_j)+|Mx_j|^2)/2]$, and
\[
 A_t=\sum_{j=1}^2 c_j(\W(x_j)/\mu_j-I).
\]
This operator is centered on the vacuum output. The vector
$\Phi(A_t)^\dagger u$ belongs to the span of the three letters $[0]$,
$[-Mx_1]$ and $[-Mx_2]$. Writing $C(v,w)=Y(v,w)+Mv\cdot Mw$, we obtain
\begin{align*}
 \norm{A_tU}^2
 &=\sum_{i,j}\bar c_i c_j
 \left(\exp[t^2\{C(v_i,v_j)+\ii J_B(v_i,v_j)\}]-1\right),\\
 \norm{\Phi(A_t)^\dagger u}^2
 &=\sum_{i,j}\bar c_i c_j
 \left(\exp[t^2\{Mv_i\cdot Mv_j-\ii J_A(Mv_i,Mv_j)\}]-1\right).
\end{align*}
For the second equality the coefficients of the adjoint are conjugated,
so interchange $i,j$ after taking the inner product. Divide the difference
by $t^2$ and let $t$ decrease to zero. The limit is exactly the strict
negative number in \eqref{eq:seed}. Fix a positive $t$ where the difference
is negative and take $w$ along the pulled adjoint vector.

For an integer $l>0$ use the square of controls
$s_{ij}=ix_1+jx_2$, $0\le i,j\le l$. In each row $i,j<l$ of the register
test put the constant coefficient of $A_t$ on the diagonal, and the
two Weyl coefficients in the columns $(i+1,j),(i,j+1)$ respectively,
multiplying the coefficient of $x_h$ by
$\exp[-\ii J_B(s_{ij},x_h)]$. Leave the other rows zero. Acting on the
joint image, the good rows are exactly $\W(s_{ij})A_t$ applied to the
old image, divided by $l+1$. Hence the centered expectation remains zero.
Both the transition amplitude and the forward squared norm are multiplied
by $p_l=l^2/(l+1)^2$. Since $p_l\to1$, the squared transition still exceeds
the forward squared norm for a finite $l$. Its adjoint cost is finite.
This proves \eqref{eq:pair} directly on a finite channel. Repetitions
of a control label cause no issue, since its register indices are distinct.

\section{Grouping inputs by excitation number}\label{sec:group}
Take $n\ge1$ copies of \eqref{eq:pair} in one group. Write
$u_0=U^{\otimes n}$, $w_0=W^{\otimes n}$ and $J_0=T_0^{\otimes n}$.
We call a group in state $w_0$ excited. Fix a positive integer $J$.
For $M>J$ groups let $Z_i$ be the sum of the words with exactly $i$
excited groups and the others in $u_0$, divided by $\binom Mi^{1/2}$.
The $Z_i$ are orthonormal joint images. Put $Z_{-1}=0$ and
$T=M^{-1/2}\sum_{j=1}^M (J_0)_j$.

For each $n$ we can choose a finite $M$ such that, for $0\le i\le J$,
\begin{equation}\label{eq:group}
 \norm{T Z_i-\sqrt i\,Z_{i-1}}^2\le C_J\ee^{-an},\qquad
 \norm{T^\dagger Z_i}^2\le C_J\ee^{kn},
 \qquad C_J=4(J+1).
\end{equation}
In addition $\norm{TZ_0}^2\le\ee^{-an}$.
To see this, let $L$ be $J_0$ or $J_0^\dagger$. Both are centered on
$u_0$. In the normalized sum acting on $Z_i$, the coefficients on
$Z_{i-1},Z_{i+1},Z_i$ are respectively
\begin{align*}
 &\sqrt{i(1-(i-1)/M)}\,\ip{u_0}{Lw_0},\\
 &\sqrt{(i+1)(1-i/M)}\,\ip{w_0}{Lu_0},\qquad
 (i/\sqrt M)\,\ip{w_0}{Lw_0}.
\end{align*}
For example each word with $i-1$ excitations has $M-i+1$ possible
predecessors. Multiplying this count by
$\sqrt{\binom M{i-1}/(M\binom Mi)}$ gives the first coefficient
apart from its matrix entry. The other counts are $i+1$ and $i$.

Let $\Pi$ project off the two letters. The remaining contributions
have squared norms $(1-i/M)\norm{\Pi Lu_0}^2$ and
$(i/M)\norm{\Pi Lw_0}^2$. Indeed two words with a perpendicular letter
are orthogonal unless its site and all other letters agree. The two
contributions differ in the number of other excitations.
For $L=J_0$ the first matrix entry is one. After subtracting
$\sqrt i\, Z_{i-1}$ the limiting squared error as $M\to\infty$
is at most $(i+1)\norm{J_0u_0}^2\le(i+1)\ee^{-an}$.
For the adjoint the lowering entry has modulus at most $\ee^{-an/2}$.
The remaining limiting squared norm is at most
$(i+1)\norm{J_0^\dagger u_0}^2\le(i+1)\ee^{kn}$.
Choose $M$ for the whole finite list. At $i=0$ centering gives the
additional bound directly. All these inputs have finite energy.

\section{A fixed physical dilation}\label{sec:dilation}

\subsection{Coordinates and signs}
The axes below are chosen once. Suppress the canonical output change $L_B$
for the moment. Let $r_A=(q_A,p_A)$ be the two inputs and $(q_0,p_0)$
another two modes in vacuum. Put
\[
 C_0=\frac{K-J}{m}=\begin{pmatrix}0&T_c\\-T_c\T&0\end{pmatrix},
 \qquad T_c=(\kappa R-I)/m,\qquad e=(q_0,T_c\T p_0).
\]
Since $T_c$ is orthogonal, $e$ has covariance $I$ and commutator $C_0$
in units of $2\ii$. Take
\begin{equation}\label{eq:dilation}
       B=r_A+\sqrt m\,e,\qquad E_0=r_A+JC_0 e/\sqrt m .
\end{equation}
In canonical input coordinates these four vector equations are
\begin{align*}
 B_q&=q_A+\sqrt m\,q_0,&
 B_p&=p_A-(I+\kappa R)p_0/\sqrt m,\\
 E_q&=q_A+(I+\kappa R)q_0/m^{3/2},&
 E_p&=p_A-p_0/\sqrt m .
\end{align*}
The cross position--momentum commutators vanish by $I-I=0$ and
$(I+\kappa R)(I-\kappa R)=m^2 I$. All position--position and
momentum--momentum commutators vanish. The local commutators are $K$
and $(\kappa^2 J-K)/m^2$. The two output changes are $L_B$ and
\[
       L_E=\sqrt{m/\kappa}\,\operatorname{diag}(I,(\kappa I-R)/m).
\]
They give the canonical commutators on both sides. Thus the square map is
symplectic. It acts separately on positions and momenta, so if its position
part is $P$ its momentum part is $P^{-\mathrm T}$. A concrete implementation
on joint wavefunctions is
$\psi(v)\mapsto|\det P|^{-1/2}\psi(P^{-1}v)$. This fixes the relative
phases for all position translations. Tracing out the environment in
\eqref{eq:dilation} realizes exactly $X_H,Y_H$ of Theorem~\ref{thm:fixed}.

\subsection{One squeezing parameter, chosen by the sender}
Prepare the pure input with covariance
$\operatorname{diag}(\omega I,\omega^{-1}I)$, $\omega>0$. In the
precanonical variables the position covariances of $B,E_0$ and the
receiver-first cross covariance are
\[
 (\omega+m)I,\quad(\omega+1/m)I,\quad
 A_\omega=((m\omega+1)I-\kappa R)/m .
\]
There are no position--momentum correlations. The local canonical
symplectic eigenvalue on both sides is
\[
 \nu=\sqrt{(\omega+m)(\omega^{-1}+m)}/\kappa>1,\quad
 \gamma=\sqrt{\nu^2-1},\quad z=\sqrt{(\nu-1)/(\nu+1)},\quad
 q=1-z^2 .
\]
Indeed $m^2(\omega+1/m)(\omega^{-1}+1/m)
=(\omega+m)(\omega^{-1}+m)$. After canonical conversion, rescale
positions to variance $\nu$ and momenta reciprocally. Apply on both
environment quadratures the rotation
\[
 O_\omega=\frac{(m\omega+1)I-\kappa R}
              {\sqrt{(m\omega+1)^2+\kappa^2}}.
\]
The position cross block is positive scalar because $A_\omega O_\omega\T$
is. Its magnitude is $\gamma$, as follows either by substitution or by
inverting the joint position covariance. In fact the momentum covariance
of this pure real Gaussian is the inverse of its position covariance, so
the momentum cross block is $-\gamma I$. These are two squeezed pairs.
The rotation acts on the environment only as a basis choice. The receiver
can do every one of its own coordinate changes locally.

Write $W(r)$ for translation of positions by $2r$ and $k_r=W(r)\vac$
for a real coherent vector on two modes. An input translation by
$2\sqrt{(\omega+m)/\nu}\,r$ now gives the joint vector with real
coefficient matrix
\begin{equation}\label{eq:shift}
 V(r)=W(r)C W(Dr)^\dagger,\qquad
 C=q z^{\No_1+\No_2},\qquad
 D=\sqrt{\frac{\omega+m}{\omega+1/m}}\, O_\omega .
\end{equation}
Rows label the receiver and columns the environment. A real local
translation on the right subsystem acts by matrix transpose on the
right, equal here to adjoint. This fixes the direction of the rotation.
Real translations commute and have no Weyl phase. A common constant
phase of the joint vacuum is immaterial. In number bases each pair has
coefficients $\sqrt q\, z^j$ on $\ket{j,j}$. The geometric sum gives
unit norm and the ladder moments give $\nu=(1+z^2)/q$ and
$\gamma=2z/q$. Equivalently the pair wavefunction below satisfies the two
annihilation equations $(a_B-za_E^\dagger)\psi=(a_E-za_B^\dagger)\psi=0$,
which give the stated recurrence and normalization.

A useful exact simplification is
\begin{equation}\label{eq:D}
 D=\alpha I+\beta R,\quad
 \alpha=\frac{1+z^2}{2z}=\frac{\nu}{\gamma},\quad
 \beta=-\frac{\kappa\alpha}{1+m\omega}.
\end{equation}
For example, the square of the $I$ coefficient in \eqref{eq:shift} is
$m(\omega+m)(1+m\omega)/((1+m\omega)^2+\kappa^2)$.
The numerator exceeds the denominator by $m\omega\kappa^2$,
giving $\nu^2/(\nu^2-1)$. In particular $z\to1$ and
$D\to I-\kappa R$ as $\omega\downarrow0$. The noise, canonical gain and
vacuum environment of the physical channel have remained fixed.

\subsection{Real Gaussian kernels and the flag}\label{sec:grams}
Here are direct checks of the matrix elements used later. For a single pair
use coordinates equal to half the position quadratures and measure
$\sqrt{2/\pi}\ud x$ on each real axis. The coherent wave is
$\exp[-(x-u)^2]$. Before translations the joint wave is
\[
    \psi(x,y)=\exp[-\nu(x^2+y^2)+2\gamma xy].
\]
Change variables to $(x+y,x-y)/\sqrt2$. The widths in the exponent
are $\nu-\gamma,\nu+\gamma$ with product one. In this measure the
overlap of normalized waves $a^{1/4}\exp[-a(x-u)^2]$ and
$b^{1/4}\exp[-b(x-v)^2]$ is
\[
      (ab)^{1/4}\sqrt{2/(a+b)}\,\exp[-ab(u-v)^2/(a+b)] .
\]
This follows by completing the square and holds for all positive widths.
Taking products, or integrating out the first coordinate, gives
\begin{align}
 \ip{k_p}{k_s}&=\exp(-|p-s|^2/2),\nonumber\\
 (\bra{k_p}\otimes I)V(r)
   &= q\,\exp(-q|p-r|^2/2)\, k_{Dr+z(p-r)},\label{eq:contract}\\
 \ip{V(r)}{V(s)}
   &=\exp[-(\omega+m)|r-s|^2/(2\omega\nu)].\label{eq:inputgram}
\end{align}
For \eqref{eq:inputgram} the quadratic coefficient before substitution is
$\nu(1+\alpha^2+\beta^2)-2\gamma\alpha$.
Equation~\eqref{eq:D} gives $(\omega+m)/(\omega\nu)$, exactly the input
overlap coefficient. Each of these input states has finite photon number,
namely $(\omega+\omega^{-1}-2)/2+(\omega+m)|r|^2/\nu$.
The number form is bounded on any finite span as in Lemma~\ref{lem:cut}.

We can retain a finite span of real coherent probes with the discard flag
of \eqref{eq:flag}. This gives exact equations for every dyad in these
probes. Here is the finite linear algebra behind that assertion. Choose
orthonormal bases of the finite input span and the retained receiver span.
For each input basis vector contract its image with each receiver basis
bra. The resulting finite list spans the required success environment.
Taking coordinates of these contractions gives Kraus matrices $K_l$.
The residual $I-\sum_l K_l^\dagger K_l$ is a positive Gram matrix of
the components orthogonal to the retained receiver span. Factor the
residual as $D_0^\dagger D_0$ and use each row of $D_0$ as a Kraus
operator into the flag. It is important to separate the success and
discard Kraus labels. No orthogonality among the original translated
inputs or the probes is required. Extending an operator on the retained
space by zero on the flag leaves its two tested actions unchanged when
both its range and the range of its adjoint lie in that space.

One can check the transpose of this success block without a general PPT
argument. Write $L=D-zI$. For input labels $r,s$ and probes $p,u$ the
Gram of the contractions in \eqref{eq:contract} has kernel
\[
 q^2\exp\!\left[-\tfrac12\left(
  q|p-r|^2+q|u-s|^2+|z(p-u)+L(r-s)|^2\right)\right].
\]
Swapping $p,u$ replaces the cross coefficient $zL$ between input and
probe by $I-zD$. The diagonal cross coefficients within one pair of
labels become the corresponding normalization factors. In the bilinear
part the two diagonal blocks are $L\T L$ and $z^2 I$.
Since $(I-zD)\T(I-zD)=z^2 L\T L$ by $2z\alpha=1+z^2$,
this bilinear form is a Gram form. Its exponential is positive.
The flag is a separate positive block.

\section{Cancellation between adjacent levels}\label{sec:filter}

Write $S=\kappa R$, $h=\kappa^2$. Take $b\in\R^2$ with
$B_0=|b|^2>0$. The choice $\theta=1$ improves the ratio in
\eqref{eq:pair}, while $\theta=0$ finishes the proof. Put
\[
 x=b+\theta Sb,\qquad y=Db+x-b,\qquad
 g=Rx/\kappa,\qquad j=Dg .
\]
It is important to rotate the test center $x$ in choosing the
displacement $g$. Then $Sg=-x$, $g\cdot Sb=B_0$ and $g\cdot x=0$.
For $d>0$ set
\[
 \Lambda=|g|^2-2x\cdot g-d,\quad t=\sqrt{n/q},\quad
 \lambda=\exp(n\Lambda/2),\quad
 E_i=V(i t g),\quad V_*=V(tb).
\]
Here $i$ is an integer level and $E_0=C$. All packets use the same
finite $\omega$. For the intermediate step take
\begin{equation}\label{eq:ell}
 u=k_{tx},\quad v=k_{ty},\quad
 \ell=\ip{u}{V_*v}=q\exp[-(1-z)t^2|x-b|^2],\quad H_t=\dyad u v/\ell .
\end{equation}
Indeed the two displacements relative to the translated center are both
$t(x-b)$. The Hilbert--Schmidt inner product $\ip{V_*}{H_t}$ equals one.

\subsection{Bounded realizations of the filters}
For a finite real linear combination $H_t$ of dyads define
\begin{equation}\label{eq:filters}
      L=H_t C^{-1},\qquad B^\dagger=E_1^{-\dagger} C H_t C^{-1}.
\end{equation}
These formulas specify bounded finite-rank operators. For each
$\dyad u v$ the actual two matrices are
$\dyad u{C^{-1}v}$ and $\dyad{u'}{C^{-1}v}$ with
$u'=E_1^{-\dagger}Cu$. Inverses are applied only to individual
coherent vectors in their domains. In fact for $N=\No_1+\No_2$
the number series gives the norm-convergent identity
\[
          z^{\pm N} k_r
           =\exp[(z^{\pm2}-1)|r|^2/2]\, k_{z^{\pm1}r}.
\]
The squared coefficient sum is finite for every fixed $0<z<1$ and
every finite $r$. Real translations again take coherent vectors to
coherent vectors. In particular $E_1^\dagger u'=Cu$ exactly.

\subsection{An exact shift identity}
We compute on a single dyad with real centers $tx,ty$. In this
calculation the centers can have any fixed offsets, with $g$ held
fixed. Put $Y=y/z$, $J_*=j/z$ and $A=|x-J_*|^2-|x|^2$.
By the number series and translation,
\begin{align*}
 C^{-1}v&=q^{-1}\ee^{n|Y|^2/2}k_{tY},&
 u'&=\ee^{n A/2}k_{t(x+g-J_*)},\\
 E_i^\dagger k_{tr}
   &=q\ee^{-n|r-ig|^2/2} k_{t(ij+z(r-ig))}.
\end{align*}
The labels in $E_i^\dagger u'$ and $E_{i-1}^\dagger u$ coincide
because $zJ_*=j$. Their real scalar factors satisfy
\[
 A-|x+g-J_*-ig|^2+|x-(i-1)g|^2=-2(i-1)g\cdot J_* .
\]
Consequently, for $s_i=\exp[n i(i-1)g\cdot J_*/2]$,
\begin{equation}\label{eq:cancellation}
 LC=H_t,\qquad B s_i E_i=L^\dagger s_{i-1}E_{i-1}\quad(i\ge1).
\end{equation}
Indeed $BE_i$ is the dyad with vectors $C^{-1}v,E_i^\dagger u'$.
The identity is linear over the real sums used below. This calculation
avoids taking an inverse of a translated operator on an arbitrary
vector. Neither of the filters needs to be a physical channel.

Use one more helper with the main slot idle. Set
\begin{equation}\label{eq:jointtest}
 A_i=\frac{\lambda^i s_i}{\sqrt{i!}}E_i,\qquad
 \Xi=\sum_{i=0}^J A_i\otimes Z_i,\qquad
 Y_*=V_*\otimes Z_0,\qquad
 \OO=L\otimes I-\lambda^{-1} B^\dagger\otimes T^\dagger .
\end{equation}
Both $\Xi$ and $Y_*$ are joint images of finite-energy inputs, and
$\norm{Y_*}=1$. Equation~\eqref{eq:cancellation} gives
$\lambda^{-1}\sqrt i\,BA_i=L^\dagger A_{i-1}$. Hence
\begin{align}
 \OO\Xi
 &=\sum_{i=0}^J\bigl(LA_i\otimes Z_i
       -\lambda^{-1} B^\dagger A_i\otimes T^\dagger Z_i\bigr),\nonumber\\
 \OO^\dagger\Xi
 &=L^\dagger A_J\otimes Z_J
   -\sum_{i=0}^J\lambda^{-1} B A_i\otimes
       (TZ_i-\sqrt i\,Z_{i-1}).\label{eq:actions}
\end{align}
All the interior levels cancel in the second line before we estimate
any norms. Only the last level and the errors in \eqref{eq:group} remain.

\subsection{Four estimates at a common finite width}\label{sec:table}
We give upper exponents for squared Hilbert--Schmidt norms.
An entry $c$ means the squared norm is at most $\exp[n(c+\epsilon)]$
for any fixed $\epsilon>0$ with the finite choices below. Set
$e=\theta^2 h B_0$ and $D_*=h(1-\theta)^2 B_0$. Then
\begin{equation}\label{eq:table}
\begin{array}{c|l}
\text{helper term} &\text{upper exponent}\\ \hline
 L A_i & e-i(2B_0+d)\\
 \lambda^{-1}B^\dagger A_i & e-|x|^2+d-i(2B_0+d)\\
 L^\dagger A_i & D_*-i d\\
 \lambda^{-1}B A_i & D_*+(1-i)d .
\end{array}
\end{equation}
Here is the calculation. For an unweighted dyad the scalar in $A_i$
contributes $R_i=i\Lambda+i(i-1)g\cdot J_*$, apart from the constant
$1/i!$. Before adding $R_i$, the first three exponents at fixed
$\omega$ are
\[
 f_i=|Y|^2-|Y-ig|^2,\qquad f_i+A-\Lambda,\qquad
 p_i=|Y|^2-|x-ig|^2 .
\]
These follow by inserting respectively $E_i^\dagger C^{-1}v$,
the same vector paired with $u'$, and $E_i^\dagger u$.
For the fourth term use \eqref{eq:cancellation} when $i>0$.
At $i=0$ the exponent is $|Y|^2+A-|x+g-J_*|^2-\Lambda$.
Division by $\ell$ in \eqref{eq:ell} adds $2|x-b|^2/(1+z)$
to each exponent and multiplies the squared norm by the additional
constant $q^{-2}$.

As $\omega\downarrow0$, $Y\to x-Sb$, $J_*\to g+x$ and
$g\cdot J_*\to |g|^2$. Thus $A-\Lambda\to -|x|^2+d$ and
\begin{align*}
 R_i+f_i&\to-i(2B_0+d),\\
 R_i+p_i&\to |x-Sb|^2-|x|^2-id .
\end{align*}
The normalization exponent tends to $e$, and
$e+|x-Sb|^2-|x|^2=D_*$. The fourth exponent at zero tends
to $D_*+d$ after normalization. This proves the table.

To implement the bounds, first fix $J$ and a strict tolerance.
Continuity at $z=1$, $D=I-S$ gives one sufficiently small
$\omega>0$ for all rows and levels. For the final step $\theta=0$
we omit division by $\ell$ and use a finite sum with fixed offsets
chosen after fixing $\omega$. Here $e=0$. Replacing $x,y$ in the
unweighted dyad calculation by $x+u_l/t,y+v_l/t$ changes every
exponent by a quantity tending to zero as $n\to\infty$.
The displacements $g,j$ and weights stay fixed in this substitution.
Choose $n$ sufficiently large for every offset. The triangle inequality
absorbs fixed coefficients, factorials and finite sums into any further
positive tolerance. Finally choose $M$ as in Section~\ref{sec:group}.
No packet has zero width.

\section{Improving the ratio}\label{sec:gain}
Take $\theta=1$, $0<d<a$ and choose $B_0$ and $J$ so that
\[
 |x|^2=(1+h)B_0=k+d,\qquad Jd\ge a-d .
\]
Then $D_*=0$ and $e=h(k+d)/(1+h)$. In the first line of
\eqref{eq:actions} the exponent for the terms with $T^\dagger$ is
at most $e-|x|^2+d+k=e$, by \eqref{eq:group}. The other forward
terms have exponent at most $e$ as well. In the second line the
top term has exponent $-Jd$ and the errors have exponents at most
$d-a$. Thus for every sufficiently small $\epsilon>0$ we can arrange
\begin{equation}\label{eq:small}
 2\norm{\OO\Xi}\le\exp[n(e+\epsilon)/2],\quad
 2\norm{\OO^\dagger\Xi}\le\exp[-n(a-d-\epsilon)/2],\quad
 \norm{\OO^\dagger\Xi}\le1/4 .
\end{equation}

A separate estimate is needed for the transition. Against $Y_*$,
only $i=0$ contributes from the first sum of $LA_i\otimes Z_i$,
giving exactly one by \eqref{eq:ell}. For the other sum use
\[
 |\ip{Z_0}{T^\dagger Z_i}|^2\le\norm{TZ_0}^2\le\ee^{-an}.
\]
The largest squared overlap exponent is at most
$e-|x|^2+d-a=-B_0+d-a<0$. Hence
$|\ip{Y_*}{\OO\Xi}|\ge3/4$ for the same sufficiently large $n$.

\paragraph{Centering and normalization.}
Let $s=\norm\Xi>0$, $U'=\Xi/s$, $c=\ip{U'}{\OO^\dagger U'}$, and
$A_0=\OO^\dagger-cI$. Then
\[
 \norm{A_0 U'}\le\norm{\OO^\dagger U'},\qquad
 \norm{A_0^\dagger U'}\le\norm{\OO U'},\qquad
 |c|s\le\norm{\OO^\dagger\Xi}.
\]
The first two follow by orthogonal subtraction on $U'$.
Consequently
$|\ip{U'}{A_0Y_*}|\ge(3/4-1/4)/s=1/(2s)$.
Let $Y_0=Y_*-\ip{U'}{Y_*}U'$. This subtraction leaves the transition
unchanged, so $0<\norm{Y_0}\le1$. Put
\[
 W'=Y_0/\norm{Y_0},\qquad T'_0=A_0/\ip{U'}{A_0 W'} .
\]
These two orthonormal joint images remain in the span of $\Xi,Y_*$, so
both preimages have finite energy. The new operator is centered with
unit transition. Crucially
\[
 \norm{T'_0 U'}\le2\norm{\OO^\dagger\Xi},\qquad
 \norm{(T'_0)^\dagger U'}\le2\norm{\OO\Xi}.
\]
Both factors $s$ have canceled. We obtain new exponents
$k'=n(e+\epsilon)$ and $a'=n(a-d-\epsilon)$. Their ratio can be
made arbitrarily close from below to
\[
 \frac{(a-d)(1+h)}{h(k+d)}.
\]
As $d\downarrow0$ this tends to $(1+1/h)a/k$.
Choose $d$ first and then $\epsilon$ small enough that the gain
factor exceeds $1+1/(2h)$. For example, with $\epsilon=d$ the ratio
$(a-2d)/(e+d)$ exceeds $(1+3/(4h))a/k$ for all sufficiently small
positive $d$, by the same strict limit. Each round uses only a finite number of
levels and copies of the preceding finite block. Since $h>0$ is
fixed, after finitely many rounds $a>hk$.

\section{The final comparison}\label{sec:last}

Now take $\theta=0$. Choose $d>0$ small enough that
$h(k+d)<a-d$ and take
\[
 k+d<B_0<(a-d)/h,\qquad Jd>a .
\]
For instance take $d=(a-hk)/(4(1+h))$ and $B_0=k+2d$.
Then $a-d-hB_0=(3+2h)d$, so the first two strict inequalities
have room even for an exponent error of $d/2$.
Here $e=0$ and $D_*=hB_0$. In \eqref{eq:actions} the exponents
of the forward terms with $i>0$ in the first sum are at most
$-2B_0-d$. All terms with $T^\dagger$ have exponent at most
$k+d-B_0<0$. The adjoint terms have upper exponents
$D_*-Jd<0$ and $D_*+d-a<0$. Only $LC\otimes Z_0$ remains.
We need this vector to approximate $Y_*$. A single normalized dyad
could still have a large constant norm.

\begin{lemma}[Real-displacement approximation]\label{lem:density}
Finite real linear combinations of $k_u\otimes k_v$, $u,v\in\R^2$,
are dense in the real coefficient subspace of the two-pair Hilbert space.
\end{lemma}
\begin{proof}
For a square-summable coefficient vector orthogonal to the products,
multiply the coherent overlap by
$\exp[(|u|^2+|v|^2)/2]$. The resulting power series has coefficients
$c_\alpha/\sqrt{\alpha!}$, $\alpha\in\mathbb N^4$. It converges
absolutely and locally uniformly for four complex arguments $t_j$ by
Cauchy--Schwarz and
$\sum_\alpha |t^\alpha|^2/\alpha!=\exp(\sum_j |t_j|^2)$.
It vanishes on $\R^4$. The one-variable identity theorem successively
in each variable gives vanishing of every coefficient. The same proof
works in the complex Hilbert space using complex linear combinations.
\end{proof}

First fix a finite $\omega>0$ retaining the strict sign of all these
entries, using Section~\ref{sec:table}. At this value of $\omega$ choose a
finite real sum $H=\sum_l c_l\dyad{k_{u_l}}{k_{v_l}}$ with
$\norm{H-C}_2<1/20$ in Hilbert--Schmidt norm. This is possible by
Lemma~\ref{lem:density}. The real diagonal coefficients of $C$ have
squared sum $q^2(\sum_{j\ge0}z^{2j})^2=1$.
Use
\[
 H_t=W(tb)H W(tDb)^\dagger
   =\sum_l c_l\dyad{k_{tb+u_l}}{k_{tDb+v_l}} .
\]
Then $\norm{H_t-V_*}_2<1/20$. Construct \eqref{eq:filters} term by
term with this $H_t$, omitting the scalar division in \eqref{eq:ell}.
All the bounds persist by Section~\ref{sec:table} and the adjacent
terms still cancel exactly by \eqref{eq:cancellation}.

Now $LC\otimes Z_0$ in \eqref{eq:actions} lies within $1/20$ of $Y_*$.
Choose a finite $n$ for which the sum of the other forward norms is
at most $1/20$ and the sum of reverse norms is at most $1/10$. Then
\[
 |\ip{Y_*}{\OO\Xi}|\ge9/10,\qquad \norm{\OO\Xi}\le11/10,\qquad
 \norm{\OO^\dagger\Xi}\le1/10 .
\]
Since $(11/10)^2+(1/10)^2<2(9/10)^2$, Lemma~\ref{lem:cut} applies.
All the receiver dyads used at this finite choice fit in the span of a
finite list of coherent probes. If using finite readouts from the start,
\eqref{eq:flag} on that span therefore gives the same dyad actions.
For the distance estimate the flagged target is still a unit vector, and
its inner product with the leading dyad sum is unchanged. The leading
norm is also unchanged. This proves the positive direction of
Theorem~\ref{thm:fixed}, and completes both the private implication and
Corollary~\ref{cor:zoo}.

\paragraph{Sensitivity to added noise.}
Smith, Smolin and Yard noted that $\mathcal S$ lies on the PPT
boundary \cite[p.~3]{ssy}. The same is true of each $\HH_\kappa$, even
among physical channels of fixed noise. To see it, write
$g=\kappa^{-1/2}$. In $X_H$ replace the momentum block $gR$
by $gR+(t/g)I_2$. Then $F$ in \eqref{eq:cp} becomes $F+tJ$.
The new CP matrix is $(1-t/2)G+(t/2)G'$, positive for $0\le t\le2$.
On $x+\ii y$ with $x=(m,0,0,0)\T$, $y=(0,0,-\kappa,1)\T$
the quadratic form of $G'$ vanishes, while that of $G'-\ii tJ$
is $-2tm\kappa$. Thus arbitrarily small physical changes of gain
can destroy PPT.

Fix a non-PPT Gaussian partner, $\kappa>0$, and a real positive
semidefinite covariance $Z$. Replace $Y$ on the helper output by
$Y+\epsilon Z$. For some $\epsilon_0>0$ the joint quantum and
private capacities are positive for all $0\le\epsilon<\epsilon_0$
and every positive mean photon budget. The helper alone still has
both capacities zero, since the addition preserves the two positive
semidefinite tests in \eqref{eq:cp}.

Indeed, choose the finite block and strict test of
Lemma~\ref{lem:cut} before varying $\epsilon$. Keep the input
matrix units and trace-preserving local readout fixed. The multiplier
on each perturbed output characteristic is
$\exp(-\epsilon x\T Zx/2)$. To see the displacement interpretation,
factor $Z$ as a real Gram form
$\ip{Lx}{Ly}=x\T Zy$ in a complex Euclidean space of dimension $s$.
Give $z$ density $\pi^{-s}\ee^{-\norm z^2}$ there. The real linear
map $L^\sharp$ determined by $[L^\sharp z,x]=[z,Lx]$ exists by
nondegeneracy. Displacement by $\sqrt{\epsilon/2}\,L^\sharp z$
multiplies a Weyl coefficient by $\exp(\ii\sqrt{2\epsilon}[z,Lx])$,
whose integral is the stated multiplier. This includes singular $Z$.

On the whole block the output characteristics therefore converge
pointwise. By the continuity argument in Appendix~\ref{app:dictionary},
all entries of the decoded Choi matrix converge. By
\eqref{eq:variance} and Lemma~\ref{lem:cut} the strict test uses
only matrix elements of the adjoint on the fixed observables
$O$, $O^\dagger O$ and $OO^\dagger$. These depend linearly on
the Choi matrix. Thus the strict inequality persists for some
interval, independently of the choice of Kraus operators. The
finite input energy bound has not changed. Repetition and vacuum
padding as in the proof of Theorem~\ref{thm:fixed} give positive
rates at each positive budget. The interval may depend on the
partner.

\appendix
\section{From finite experiments to oscillator channels}\label{sec:correspondence}
\subsection{The operational definition in phase space}\label{app:dictionary}

The proof assistant uses quantum characteristic functions directly,
including for non-Gaussian states. Here we identify this description
with the usual trace-class description. The identification explains
which operations the quantifiers in the capacity definitions allow.

\paragraph{The matrix test.}
For a finite label set let $f_{ij}$ be continuous functions on the
real test space of all modes. Write $[x,y]=x\T Jy$. The positivity
test, denoted by \texttt{Normal}, is
\begin{equation}\label{eq:normal}
 \left(\ee^{\ii[x_a,x_b]} f_{i_a i_b}(x_b-x_a)\right)_{a,b}
       \succeq0
 \quad\text{for every finite list }(i_a,x_a).
\end{equation}
Repeated labels are allowed. This is precisely the condition that
$f_{ij}(x)=\tr(\rho_{ji}\W(x))$ for a positive trace-class block
matrix $(\rho_{ij})$. The reversed indices agree with the convention
$\ip{\xi_i}{\W(x)\xi_j}$ for a purification. To see this, take a
Gram representation of \eqref{eq:normal} by vectors $v_i(x)$ on their
closed linear span. On generators set
\[
 U(y)v_i(x)=\ee^{-\ii[y,x]}v_i(x+y).
\]
The Gram identity makes this rule isometric and $U(-y)$ inverts it.
It gives $U(y)U(z)=\ee^{-\ii[y,z]}U(y+z)$. Continuity of the
coefficients gives strong continuity on the generators and then
on the whole span.

The following construction gives the multiplicity statement in the
normalization used here \cite[Thm.~4]{derez}. Identify the test space
with $\C^m$, with $[x,y]=\operatorname{Im}\ip{x}{y}$, and put
$g(x)=\exp(-\norm{x}^2/2)$. Define a bounded operator by the
vector integral
\[
 P v=\pi^{-m}\int g(x)U(x)v\,\ud x .
\]
It is self-adjoint by reflection. In a matrix element of $PU(t)P$
write $z=t+y-x$, with $x$ the variable of the left integral
after taking the adjoint. The factor multiplying the matrix element
of $U(z)$ is
$g(x)g(y)\exp(\ii[y,t]+\ii[x,t+y])$. Put $x=l+(t-z)/2$.
The integral in $l$ is
\[
 \ee^{-\norm{t-z}^2/4}
 \int \ee^{-\norm l^2+\ii[l,t+z]}\ud l
   =\pi^m g(t)g(z).
\]
The product of the two original Gaussians dominates the scalar
integrand up to a constant. Thus $PU(t)P=g(t)P$, and $P$ is a
projection. If $v$ is orthogonal to every translate of its range,
$\ip{v}{U(-y)P U(y)v}=0$ for every $y$. These are the Fourier
coefficients of the continuous integrable function
$g(x)\ip{v}{U(x)v}$, up to the constant and the invertible frequency
change coming from $2[x,y]$. Fourier inversion at zero gives $v=0$.

Consequently, the translates of a basis of $P\mathcal H$ give
orthogonal copies of the completed span of vectors $\ket{x}$ with
\[
 \ip{x}{y}=\ee^{\ii[x,y]} g(y-x),\qquad
 \W(y)\ket{x}=\ee^{-\ii[y,x]}\ket{x+y}.
\]
Here the inner product on the left is between the indicated coherent
vectors. In this representation $P=\dyad{0}{0}$ by the same Gaussian
integral and the compression identity. A bounded operator commuting
with the Weyls commutes with $P$, hence is scalar on the vacuum
and all its translates. Taking entries in a basis of the multiplicity
space shows that every intertwiner of two amplifications is the
identity on the oscillator tensored with an operator between the
multiplicity spaces. This proof includes $m=0$ and arbitrary
multiplicity. In particular $U$ is unitarily equivalent to
$\W\otimes I$.

If $S$ is a real symplectic isomorphism and $l$ is real linear,
$x\mapsto\ee^{\ii l(x)}\W(Sx)$ is again regular with the same
multiplier. Its commutant is scalar by surjectivity of $S$.
The multiplicity space is therefore one dimensional, proving
unitary implementation of the change and phase.

Take $\xi_i=v_i(0)$ and trace the multiplicity space out of
$\dyad{\xi_i}{\xi_j}$ to obtain $\rho_{ij}$. Conversely, for a positive
trace-class block, the columns of its positive square root give
such a purification by collecting the components with the same
label. More explicitly the trace pairing has the form
\[
 A\longmapsto\sum_s\ip{u_s}{A v_s},\qquad
 \sum_s\norm{u_s}^2,\ \sum_s\norm{v_s}^2<\infty .
\]
It pairs $A$ with $\sum_s\dyad{v_s}{u_s}$, an absolutely convergent
nuclear sum by Cauchy--Schwarz. The sum of diagonal entries in any
orthonormal basis gives the same pairing by Parseval. A positive
operator has such a representation with $u_s=v_s$ exactly when
its diagonal sum is finite, by applying the square root to that
basis. The trace is read at zero.

For a general bounded operator $T$ the criterion is finite diagonal
sum of $|T|=(T^*T)^{1/2}$. Indeed the isometry
$|T|u\mapsto Tu$ on the range extends to a partial isometry $V$
by completion and zero on the orthogonal complement.
If $|T|$ has finite trace, its square root and $V|T|^{1/2}$
give the two square-summable families for $T$. Conversely
$V^*T=|T|$ has such a representation whenever $T$ does.
In this convention
\[
 \norm T_1=\tr|T|=\sup_{\norm A\le1}\operatorname{Re}\tr(AT).
\]
The same two families give the upper bound by Cauchy--Schwarz,
and $A=V^*$ attains it. Concatenating these families for an
absolutely summable series in trace norm proves completeness.
For self-adjoint traceless $T$, taking the self-adjoint part
of $A$ and writing it as $2M-I$ shows that
$\sup_{0\le M\le I}\tr(MT)=\norm T_1/2$.

For uniqueness, suppose the pairing vanishes on every Weyl
operator. Then $u=(u_s)$ is orthogonal to the closed span of the
orbit of $v=(v_s)$ under $\W\otimes I$. Its orthogonal projection
commutes with every $\W(x)\otimes I$ and therefore with $A\otimes I$
for every $A$, by the intertwiner statement. Hence the pairing
vanishes everywhere. An arbitrary label set requires only the matrix
tests on all finite subfamilies. The common Gram construction still
gives one multiplicity space. For a sum of mode spaces the coherent
inner products multiply, so the map $\ket{x,y}\mapsto\ket{x}\otimes
\ket{y}$ is unitary by totality and intertwines the Weyls.

\paragraph{Quadratures and covariance.}
Here is a domain argument for the passage between the Weyls and
the usual moments. It works also in a purification. Write
$U_x(t)=U(tx)$, and define $R(x)v=w$ when $U_x(t)v$ has norm
derivative $\ii w$ at zero. This graph is symmetric by
$U_x(t)^*=U_x(-t)$. For any $a$ put
$F_a(s)=\int_0^s U_x(t)a\,\ud t$. Translation of the interval gives
\[
 R(x)F_a(s)=-\ii(U_x(s)a-a).
\]
These vectors have dense span since $F_a(s)/s\to a$.
If $\ip{u}{w}=\ip{R(x)u}{v}$ on the domain, use $u=F_a(-s)$
and move the Weyls to the right to obtain
$U_x(s)v=v+\ii F_w(s)$. Differentiation gives $R(x)v=w$.
This proves self-adjointness, with $U_x$ the unitary group of
the generator. The Weyl product gives
\[
 R(x)U(y)v=U(y)R(x)v-2[x,y]U(y)v
\]
on the domain of $R(x)$. Pair this identity at $ty$ with any
$u$ in that domain, moving the left generator onto $u$.
If $v$ and $R(x)v$ are in the domain of $R(y)$, differentiation
and self-adjointness give $R(x)R(y)v=R(y)R(x)v+2\ii[x,y]v$.

For a unit vector $v$ in the common first-order domain write
$f(x)=\ip{v}{U(x)v}$ and $r_x=R(x)v$. The map $x\mapsto r_x$
is real linear. Indeed the derivative of the Weyl phase for
$tx,ty$ vanishes at zero, and $U_x(t)$ applied to a converging
difference quotient preserves its limit. Define
\[
 d(x)=\ip{v}{r_x},\qquad
 V(x,y)=\operatorname{Re}\ip{r_x}{r_y}-d(x)d(y).
\]
The first expression is real by symmetry. Then
\begin{align*}
 \left.\frac{\ud}{\ud t} f(tx)\right|_{t=0}&=\ii d(x),\\
 \lim_{s,t\to0}\frac{f(ty-sx)-f(-sx)f(ty)}{st}&=V(x,y).
\end{align*}
Here $s,t$ tend independently through nonzero real values.
To check the second identity, put $a_s(x)=(U_x(s)v-v)/s$.
The inner product of $a_s(x),a_t(y)$ equals the displayed
quotient plus
\[
 \frac{\ee^{\ii st[x,y]}-1}{st}f(ty-sx)
 +\frac{f(-sx)-1}{s}\frac{f(ty)-1}{t}.
\]
The quotient is unchanged by $(x,y,s,t)\mapsto(y,x,-t,-s)$.
Subtracting the two formulas and taking limits gives
$\ip{r_x}{r_y}-\ip{r_y}{r_x}=2\ii[x,y]$ on the first-order
domain. This proves the asserted limit and the uncertainty
inequality, since the centered Gram matrix is $V+\ii J$.

Conversely, the two scalar limits imply the operator statements.
For $y=x$ the inner products of the two quotients tend to a
common real limit, also along $s=t$. Expanding the squared norm
of their difference proves the Cauchy criterion and gives the
norm derivative. Substitution recovers the stated moments.
All these tests use only $f$ and so apply to every purification
of the same trace-class state.

For $f(x)=\exp(-V(x,x)/2+\ii d(x))$ with symmetric $V$,
the first limit follows by differentiation. In the second,
$f(ty-sx)=f(-sx)f(ty)\exp(st V(x,y))$. Products of normalized
characteristics add both moments in the displayed tests, as is
seen by subtracting the two products in the numerator one factor
at a time. The same calculation applies to the scalar noise
factor alone. Substitution in \eqref{eq:weyl} therefore gives
the stated affine mean and covariance maps for every input with
finite second moments.

For an encoder from dimension $D$, impose $f_{ij}(0)=\delta_{ij}$.
The preceding vectors are then orthonormal. They define the Stinespring
isometry of the encoder, with
$f_{ij}(x)=\tr(\mathcal E(\dyad{j}{i})\W(x))$. This parametrizes
all encoders, with no cutoff or finite Kraus rank requirement on the
oscillator side. For private messages use one normalized scalar function
per message. Tensor systems use the product multiplier, so that one
matrix test on the entire block allows correlations between all slots.
The channel acts entrywise by \eqref{eq:weyl}, with the factor
$\exp(\ii d\T x)$ restored. Complete positivity in this picture also
follows directly by Schur multiplication by the noise Gram matrix.

Conversely, test complete positivity at output points $y_a$ on
input vectors $\W(-X\T y_a)\vac$. They cancel the input translations
and leave the phase of the residual commutator
$J_{\rm out}-XJ_{\rm in}X\T$ multiplying the noise characteristic.
Remove the displacement by diagonal phases. At $0,sx,sy$ test the
resulting Gram matrix on $(-1-\ii,1,\ii)$ and divide by $s^2$.
The limit at zero is the uncertainty inequality for $x+\ii y$,
which is the complete positivity condition. For transposition,
the output commutator changes sign and the same calculation gives
the PPT criterion. The two calculations require no invertibility
of the gain or noise.

\paragraph{Local operations and arbitrary references.}
Write $T$ for a linear operation on trace class, completely positive
on all finite blocks and trace nonincreasing on positive inputs.
For $u,w$ square-summable families, apply the two-label test to
their block. The new columns have norms at most $\norm u,\norm w$,
respectively. Thus the trace norm of the new off-diagonal block is
at most $\norm u\,\norm w$. Polar decomposition factors any trace-class
operator in this way with both squared norms at most its trace norm,
by using the square root of the modulus and its polar translate.
Consequently $T$ is contractive. Its dual on bounded operators is
normal, since every trace-class pairing after the dual map is again
a trace-class pairing.

To see the equivalence with ultraweak continuity, let $l$ be a
trace-class pairing composed with the map. If $l$ vanishes on
the intersection of the kernels of finitely many trace-class
pairings, it factors through their finite vector of values.
Extending the resulting functional on the range to the coordinate
space writes $l$ as a linear combination of those pairings. In
the other case, for every finite set of pairings one can choose an
operator annihilated by that set with $l$-value one. Ordered by
inclusion, these operators tend ultraweakly to zero, contradicting
continuity. The converse follows by testing each pairing.

To construct a dilation directly, proceed as follows.
On pairs of input and output vectors use the kernel
\[
 ((u,e),(v,f))\longmapsto
       \tr\big(T(\dyad{v}{u})\dyad{e}{f}\big).
\]
It is positive by the finite-block test. In a purification of the
output block, its Gram vectors are the columns contracted with
the respective output vectors. Write the abstract Gram vectors as
$q_e(u)$ in their completed span. Testing against every Gram vector
shows linearity in $u$. For an orthonormal output basis $(e_i)$,
\[
 \sum_i\norm{q_{e_i}(u)}^2=\tr T(\dyad{u}{u})\le\norm u^2.
\]
Hence $Vu=\sum_i e_i\otimes q_{e_i}(u)$ is a contraction. The
matrix elements show $T(\rho)=\tr_{\rm env}(V\rho V^*)$ on vector
dyads and therefore everywhere. Trace preservation makes $V$ an
isometry. The dual $B\mapsto V^*(B\otimes I)V$ is completely positive
and subunital. Conversely, a normal completely positive subunital
map has a trace-class predual by normality. For any positive input
block the kernel of its proposed output block on pairs $(i,e)$ is
positive by applying the dual map to the positive matrix
$(\dyad{e_a}{e_b})_{ab}$ and pairing with the purifying columns.
The same basis sum reconstructs positive trace-class blocks. Testing
the identity gives the trace bound.

Tensoring $V$ with any identity defines the unique extension acting
entrywise on all reference blocks. Its dual acts on product observables
by the identity on the reference and the dual map on the output.
For an instrument, countable additivity in bounded pairings passes
to these blocks and hence to the extended operation in trace norm.
Indeed the trace norm of each off-diagonal image is bounded by
the sum of the two diagonal traces, which sum over disjoint events
to at most the sum of the two input traces. The norm-convergent
series is determined by its reference blocks. These arguments
apply also to nonseparable ancillary spaces.

\paragraph{Readouts.}
The entry $b,c$ of the linear readout applied to the characteristic of
$\rho$ is $\bra{c}\mathcal D(\rho)\ket{b}$. Thus the joint finite array
after decoding is the \emph{full transpose} of the usual Choi matrix.
For the effective Kraus operators $K_l$ its $(i,b),(j,c)$ entry is
$\sum_l\overline{(K_l)_{bi}}(K_l)_{cj}$. The sum of its
$(j,j),(i,i)$ entries divided by $D^2$ is the entanglement overlap.
The readout preserves the trace and must preserve \eqref{eq:normal}
with any retained system and finite reference. With the retained
system trivial, this already gives ordinary complete positivity on
trace class after undoing the entry convention. Positivity and trace
preservation imply boundedness there by decomposing a trace-class
operator into positive and negative real and imaginary parts.

More explicitly, set $\Omega=\sum_i\ket{i,i}$. The input projector
is $\dyad{\Omega}{\Omega}/D$ and its reduced input is $I/D$.
If $\Psi$ is the effective channel, its output with the reference is
$D^{-1}\sum_{i,j}\dyad{i}{j}\otimes\Psi(\dyad{i}{j})$.
The overlap with the original projector gives the two factors of
$1/D$. For classical decoding, the diagonal entries of a readout
are positive functionals on trace class summing to the trace.
They therefore come from effects summing to the identity. Conversely,
return the probabilities of an arbitrary finite POVM as a diagonal
matrix. It is completely positive, since each effect gives a positive
matrix on every positive block input.

For clarity, the stronger-looking retained-system test in the code
admits every physical decoder. Let $h$ pass the joint test with a retained
system whose multiplier is $\chi$. For each finite list $(i_a,z_a)$ in
that system the functions
\[
 g_{ab}(y)=\chi(z_a,z_b)h_{i_a i_b}(z_b-z_a,y)
\]
pass \eqref{eq:normal} on the decoded modes by substitution. Applying
an arbitrary channel to the resulting positive block matrix gives the
required positive array. This reasoning uses only the joint test,
$|\chi|=1$ and $\chi(z,z)=1$. Continuity also holds with that generality.
Take two labels and retained points $0,z$. The two diagonal blocks
$A,B$ are independent of $z$. After removing a scalar phase the
off-diagonal block has characteristic $h_{ij}(z,\cdot)$ and can be
written $A^{1/2} C_z B^{1/2}$ up to the index convention, with
$\norm{C_z}\le1$ by block positivity. Indeed the bound on the mixed
form is Cauchy--Schwarz in the two diagonal seminorms, giving a
contraction between the closures of the corresponding ranges.
Finite-rank approximation of both square roots in Hilbert--Schmidt
norm thus gives uniform finite-dimensional approximation in trace
norm. The family is relatively compact. Pointwise continuity and
uniqueness of the characteristic identify every subsequential limit,
giving trace-norm continuity and hence continuity after decoding.
The linear formulas in the formal definitions extend over all functions.
Only the characteristic span is tested. On a vector-space complement
one may return the value at zero times any fixed trace-one state.

\paragraph{Continuity at a normalized limit.}
We record the pointwise convergence argument used for added noise.
Suppose positive trace-class operators $\rho_t$ of fixed trace
have characteristics converging pointwise to that of $\rho_0$
of the same trace. Then
$\tr(\rho_t A)\to\tr(\rho_0 A)$ for every bounded $A$.
First take $A=\dyad{x}{y}=\W(x)P\W(-y)$ for coherent vectors.
By the formula for $P$, the trace is an integral of translates of
the characteristic with phases, dominated by the fixed trace times
$\pi^{-m}g$. This integral identity follows also on an amplification,
by taking coordinates of the vector integral, so dominated convergence
applies. Uniform boundedness by the trace and totality give the
claim for arbitrary rank-one operators. Now let $R$ be a finite-rank
projection. The terms with $RA$ converge, and
\[
 |\tr(\rho_t(I-R)A)|\le
    \norm{A}\sqrt{\tr\rho_t}\sqrt{\tr(\rho_t(I-R))}
\]
by Cauchy--Schwarz on a purification. Choose $R$ with small omitted
trace at zero. The omitted trace at $t$ tends to that at zero since
the full traces agree. This proves the claim. Any trace-class input
is a linear combination of four positive ones by polarization of
the summable vector representation. Applying the claim to each
output and pairing with the adjoint images of the finite matrix
units gives continuity of any fixed finite readout.

\paragraph{Separable outputs from a noise split.}
We give a direct justification of the implication used in the one-mode
criterion. It also explains why the reference may be infinite dimensional.
For a finite list of input blocks as in \eqref{eq:normal}, write
\[
 F_{ij}(y)=\ee^{-S(y,y)/2} f_{ij}(X\T y),\qquad
 G(y)=\ee^{-D(y,y)/2+\ii d\T y}.
\]
Here $Y=D+S$, $D$ covers $J_B$, and $S$ covers $F=XJ_AX\T$.
The first kernel satisfies \eqref{eq:normal} with the trivial multiplier.
Indeed the positive Gram factor from $S-\ii F$ cancels the input
phase. The second function is the characteristic function of a state
$\sigma$. Their entrywise product gives the output.

Write $F_{ij}(y)=\ip{v_i}{U(y)v_j}$ using the Gram construction
with commuting translations. In real output dimension $m$ let
$g(x)=\pi^{-m/4}\ee^{-\|x\|^2/2}$.
For $s>0$ take the Hilbert-valued Fourier transforms $h_i$ of
$x\mapsto g(x)U(x/s)v_i$, with Fourier kernel
$\ee^{-2\pi\ii z\cdot x}$. The translation formula and Plancherel give
\[
 \int \ee^{2\pi\ii s z\cdot y}\ip{h_i(z)}{h_j(z)}\,dz
       =\ee^{-s^2\|y\|^2/4}F_{ij}(y).
\]
The exponential on the left is the phase of a displacement.
Let $\sigma_z$ denote $\sigma$ displaced by that amount.
The integrable trace-class blocks
$\ip{h_i(z)}{h_j(z)}\sigma_z$ give a separable operator after
integration. Indeed the Gram matrix, transposed for the reversed
indices, and $\sigma_z$ are positive. The first factor has integrable
trace by Plancherel and the second varies continuously in trace norm,
as is seen first on vector dyads and then by trace-norm approximation.
This produces the exact output with the extra Gaussian multiplier
$\ee^{-s^2\|y\|^2/4}$.

As $s$ decreases to zero the blocks converge against all bounded
observables by the finite-section argument above. The closed convex
cone generated by pure product operators is weakly closed. In fact
every continuous real functional on the trace class has the form
$\rho\mapsto\operatorname{Re}\tr(B\rho)$ for bounded $B$, by Riesz
representation on vector dyads and density. Thus the unsmoothed output
is separable. For an arbitrary reference, compress to finite subsets
of an orthonormal basis and take the limit. These compressions converge
in trace norm, first on rank-one operators and hence on the trace class.
Conversely every separable output stays positive on transposing any
finite reference section, by continuity on that section and the
product-state test. This gives PPT. Together with the covariance split
when one side has at most one mode, this proves precisely the
entanglement-breaking equivalence needed here.

\paragraph{Necessity of the split.}
Here is a bounded-observable proof of the converse for any numbers
of modes. Let $T$ be entanglement breaking. Fix skew-adjoint bounded
operators $D_i$ on the output, $1\le i\le m$, and use an
$(m+1)$-dimensional reference, with coordinate maps $\pi_0,\dots,\pi_m$
to the output space. Put
\[
 H_i=D_i\pi_0,\quad A_i=\pi_i+H_i,\qquad
 G_{ij}=\tr(\sigma H_i^*H_j),\quad M_{ij}=\tr(\sigma A_i^*A_j).
\]
For every unnormalized separable $\sigma$ there is a matrix $P$ with
\[
  0\le P\le M,\qquad \operatorname{Im}P=\operatorname{Im}G.
\]
In fact, on a product vector $z\otimes x$, project $A_i(z\otimes x)$
orthogonally off $\C x$ and take the Gram matrix of the remainders.
They are also the remainders for $H_i$. For $x\ne0$ the removed
components of $H_i$ are multiples of $x$ with coefficients
$z_0\ip{x}{D_i x}/\norm{x}^2$, so their Gram matrix is real.
The zero case is immediate. Add the certificates for finite mixtures.
Both moments are continuous in trace norm. Since $\tr P\le\tr M$,
a convergent sequence of moments has certificates bounded in finite
dimension, and any cluster point works.

Take the input vacuum $v$ and set $w_i=T^*(D_i)v$. Apply the channel
to the unnormalized vector with reference components
$v,-w_1,\dots,-w_m$, leaving the reference alone. For its output
$\sigma$, the trace pairing gives
\[
 G_{ij}=\ip{v}{T^*(D_i^*D_j)v},\qquad M_{ij}=G_{ij}-\ip{w_i}{w_j}.
\]
Indeed the $\pi_i^*\pi_j$ term is $\ip{w_i}{w_j}$, and each cross term
equals its negative.

Use a real basis $y_1,\ldots,y_m$ of the output test space and
write $V_{ij}=\ip{X\T y_i}{X\T y_j}$ in the input one-particle
space. Put $C=Y+\operatorname{Re}V+\ii J_B$ in this basis.
Remove the displacement by $R(y)=\ee^{-\ii d\T y}\W(y)$ and take
$D_i=R(\sqrt t\,y_i)-R(-\sqrt t\,y_i)$ for $t>0$. The Weyl product
and vacuum formula give the entries of $G$ and of the Gram matrix
of $w_i$, respectively, as
\[
  2\ee^{-t(C_{ii}+C_{jj})/2}
  \big(\ee^{t Z_{ij}}-\ee^{-t Z_{ij}}\big),
  \qquad Z=C,\ V,\ \text{respectively}.
\]
For example, $T^*(R(y))v=\ee^{-Y(y,y)/2}\ket{X\T y}$.
Dividing the moments by $4t$ and letting $t\downarrow0$ gives
$G/(4t)\to C$ and $M/(4t)\to C-V$. Closedness gives
$0\le P\le C-V$ with imaginary part $J_B$.
The real parts of $P$ and $C-V-P$ add to $Y$ and cover $J_B$
and $XJ_AX\T$, since the imaginary part of the second matrix
is $-\operatorname{Im}V$. This proves the converse without
assuming finite second moments of any product decomposition.

\paragraph{A simulator in the commutant.}
Use $\W_{\rm op}(y)=\W(-y)\T$ for the opposite commutation law.
The characteristic of $\sigma\T$ in this convention is the characteristic
of $\sigma$ at $-y$. This explains the sign on the second test in
the transposed version of the joint channel. A displacement is carried
along with the same change of argument.

The Gram construction above also works with the entire input Hilbert
space as label set. Apply it to the output functions of the matrix
elements $\ip{a}{\W(x)b}$. At zero their Gram is $\ip{a}{b}$, so
the map $V$ from input labels to generating vectors is a linear
isometry. With $R$ the resulting receiver representation, the
$R(y)Va$ span a dense subspace. For the joint channel use $V'$ and
the commuting representations $R_1,R_2$. Equality of the first
marginal gives equality of the Gram matrices of $R(y)Va$ and
$R_1(y)V'a$. The corresponding isometry $T$ intertwines $R$ with
$R_1$, and $TV=V'$. Now
\[
                 M(z)=T^\dagger R_2(z)T
\]
is unital at zero, passes the matrix test on every family of vectors
and commutes with $R(y)$ by intertwining, also at $-y$. Its
compression by $V$ gives the second marginal. In the multiplicity
representation the commutant of $\W\otimes I$ is $I\otimes
\mathcal B(\mathcal K)$, where $\mathcal K$ is the environment.
Thus the simulator acts there alone. Indeed its vector matrix elements
give positive trace-class blocks by \eqref{eq:normal}. Polarization
and trace preservation extend this assignment from finite-rank inputs
to a channel on trace class. The same argument applies with an
ordinary second copy in place of the transpose.

\paragraph{Full side information.}
A binary branch $\mathcal U$ in \texttt{Split} must preserve the
matrix test, as must $\N-\mathcal U$. These are exactly completely
positive subchannels below $\N$ in completely positive order. Their
restrictions are bounded by positivity and trace nonincrease, and a
linear extension off the characteristic span has no effect.
The finite-mode oscillator spaces and the minimal dilation space
are separable. The latter is generated by
applying matrix units on the output to the images of a countable
input basis and taking closed linear span. The Heisenberg maps are
normal because they are adjoints of maps on trace class.
Here is the order argument for the correspondence with effects
\cite[Cor.~3.2]{rag}. In a minimal dilation consider vectors
$\sum_i R(y_i)Va_i$. Replace the channel by the first branch in
the Gram form of these sums. The resulting form lies between zero
and the original form, since the other branch also passes the test.
Cauchy--Schwarz makes it well defined on the span, and continuity
and Riesz representation give a positive contraction $F$. Simultaneous
Weyl translation leaves the form invariant, so $F$ commutes with
$R(y)$ and has the form $I\otimes M$. On Weyl observables, and
then on all bounded observables by uniqueness, the branch has
$\mathcal U^*(A)=V^\dagger(A\otimes M)V$. Conversely the two
effects $M,I-M$ give positive block outputs by using their square
roots on the environment. In a larger pure dilation the closed
cyclic subspace is a copy of the minimal one. Compression to it
and extension by zero preserve the branch probabilities.
This also treats infinite-dimensional ancillas.

For message $i$ write $\sigma_i$ for Eve's state and
$\bar\sigma=D^{-1}\sum_i\sigma_i$. Maximizing independently over $M_i$
gives
\[
 \sup_{(M_i)}D^{-2}\sum_{i,j}\tr M_i(\sigma_i-\sigma_j)
 =\frac1{2D}\sum_i\norm{\sigma_i-\bar\sigma}_1 .
\]
Indeed the joint state has diagonal blocks $\sigma_i/D$, with
marginals $I/D$ and $\bar\sigma$. A finite block diagonal trace-class
operator has trace norm the sum of the norms of its blocks. To see
this by duality, compress a testing contraction to each block for
one inequality, and take the direct sum of the polar contractions
for the other. Subtracting the product of the marginals gives the
displayed expression. In particular the physical split is taken
\emph{before} any local receiver compression. For achievability each
such split restricts to a binary decomposition of the finite channel
after the local operations, since both branches remain completely
positive. A secrecy bound for all those finite decompositions therefore
suffices. In the converse the second output of \eqref{eq:joint}
produces the requisite splits directly.

\paragraph{Classical registers for one-way key.}
We spell out how a normal protocol in Proposition~\ref{prop:key}
gives the data in \texttt{OneWay.Register}. Write $A,B$ for the whole
blocks and $v$ for the purifying vector on $ABE$. The commutants
of the $A$ and $AB$ Weyl systems are the bounded operators on $BE$
and on $E$, respectively, with identities understood. In particular,
a simulator in the latter commutant acts on Eve alone. The opposite Weyl convention reads the $AB'$ marginal at $(x,z)$ as the
original characteristic at $(x,-z)$.

The last assertion can be checked directly on all bounded product
observables. In a fixed orthonormal basis let $J$ denote conjugation.
The map from the opposite oscillator sending its coherent vector
at $z$ to $J\ket{z}$ is a linear unitary. Indeed, the scalar products
on both sides are the original scalar products in reverse order and
the two spans are dense. It identifies the opposite Weyl at $z$ with
$J\W(z)J=\W(-z)^{\mathsf T}$. In particular the positive state
in the opposite convention with characteristic $f(x,-z)$ represents
the ordinary partial transpose. To pass from Weyls to all bounded
products, hold one operator fixed. The other slice is normal since
it is a partial trace after multiplication by a bounded operator.
The same applies after transposition by the basis formula for the
trace pairing. Uniqueness from Weyl coefficients in each variable
therefore proves the assertion, including both marginal identities
of the extension. The same argument works with the parties exchanged.

After deferring Bob's operations, let $\mathcal I_k(S)$ be the
sender's normal operation for key $k$ and transcript in $S$, including
any retained local systems in its output. Put
$F_k(S)=\mathcal I_k(S)^*(I)$. These are effects. Indeed, on a dyad
of purifying columns $u,w$, complete positivity on the two-column
array and the trace bound give
\[
 \big|\tr\mathcal I_k(S)(\tr_{\rm aux}\dyad{w}{u})\big|
       \le\norm{u}\,\norm{w}.
\]
Riesz representation on single columns, followed by approximation
by finite columns, gives the dual effect. This also shows why the
choice of the retained space plays no role. The outcome measure
$\Lambda_k(S)$ on $BE$ pairs with a bounded $Q$ as
$\ip{v}{(F_k(S)\otimes Q)v}$. One may realize it by applying
$F_k(S)^{1/2}$ to Alice and tracing her out. Equivalently, this is
the trace of the operation on
$\tr_{BE}[\dyad{v}{v}(I\otimes Q)]$. For a representative on the
original space insert a vacuum on $A$ after that trace. This leaves
all $BE$ pairings unchanged and preserves additivity against every
bounded operator. The measures are countably additive in trace norm
by positivity and countable additivity of their traces. They sum
over all outcomes to the original $BE$ marginal, so they are
supported on its separable support even for a nonminimal purification.

Let $\mu(S)=\sum_k\tr\Lambda_k(S)$ be the transcript law. Write
$\Lambda_k(S)=\int_S L_k(t)\ud\mu(t)$. To construct these densities,
fix a basis. Only countably many diagonal entries of the total measure
are nonzero. The other basis vectors are killed by all the positive
operators $\Lambda_k(S)$. Take scalar Radon--Nikodym derivatives
of the remaining entries, using real and imaginary parts. On a common
conull set all finite sections are positive by testing rational complex
vectors and using continuity. All finite diagonal sums are bounded by
one. Their limit, summed over $k$, equals one almost everywhere by
monotone convergence. The positive kernels give Gram vectors with
summable squared norms. Expanding them in an orthonormal basis and
taking the adjoint gives square-summable columns, hence positive
trace-class operators $L_k(t)$. On the exceptional set put zero.
Finite sections converge in trace norm by the column construction.
This proves measurability, and bounded convergence first in one
index and then the other gives the integral identity against every
bounded operator. The argument also applies to the simulated states.
Equality of the measures, tested on matrix units in the joint
separable support, gives a common exceptional set.

For any uniformly bounded weakly measurable field $Q_k(t)$ of
self-adjoint operators on $BE$, set
\[
    \mathcal L(Q)=\sum_k\int\tr[L_k(t)Q_k(t)]\ud\mu(t).
\]
The pairing is measurable by finite sections. This expectation is
positive and real linear. On constant fields it is the original
vector expectation. These are the only requirements in the formal
argument, which reads a field through its real quadratic forms.
For a finite transcript one may use the vectors
$(F_k(\{t\})^{1/2}\otimes I)v$ directly. Bob's weakly measurable
POVM gives a family of diagonal readouts by the readout argument
above. Its probabilities on all positive trace-class inputs are
measurable, again by finite sections.

Put $D_k(t)=\tr_B L_k(t)$ and
$\Delta_k(t)=D_k(t)-d^{-1}\sum_j D_j(t)$. The ideal comparison
retains the actual $ET$ marginal. The classical--quantum trace
distance is
\[
 \delta=\tfrac12\sum_k\int\norm{\Delta_k(t)}_1\ud\mu(t)
       =\sup_{0\preceq P_k(t)\preceq I}
          \sum_k\int\tr[P_k(t)\Delta_k(t)]\ud\mu(t).
\]
The tests are independent weakly measurable binary effects on $E$.
Indeed for a self-adjoint $D$ the supremum of $\tr(PD)$ over effects
is $(\norm D_1+\tr D)/2$. The contraction $2P-I$ gives one inequality.
For the other, take $P=I/2+(B+B^\dagger)/4$ for any contraction $B$.
The trace terms cancel since $\sum_k\Delta_k(t)=0$.
A countable family of tuples of effects suffices simultaneously
for all these optimizations. Restrict their matrix entries to the
countable supports of the densities and take a dense sequence in
the resulting subspace of a countable product of complex planes.
Entrywise approximation of effects there implies convergence against
the corresponding densities by finite sections and the uniform norm
bound. Successive finite maxima are attained by measurable choices,
breaking ties by index. Their values are uniformly bounded since the
densities have trace at most one. Dominated convergence proves the
formula, including for diffuse transcripts.

The same countability argument compares any two families of
densities for a fixed instrument and transcript law. Use a common
dense sequence of effects on the untouched systems, recording
their matrix entries on both supports. For each fixed test the
integrals over all events agree. By scalar uniqueness, off a single
null set the expectations agree on this countable family, hence
on every effect by approximation. The receiver effects belong to
the sender's commutant, since the two Weyl systems commute and
the amplified receiver Weyls have the same commutant as the full
receiver algebra. Hence this uniqueness applies in particular to
the transcript-dependent measurements and the secrecy error.

\paragraph{Number form and rates.}
For the quadrature axes $e_j$ in an orthonormal mode basis the formal
number test on a characteristic $f$ takes the right limit at zero of
\[
 \frac14\sum_j\left(
   \frac{2f(0)-f(te_j)-f(-te_j)}{t^2}-f(0)\right).
\]
We give a proof of the domain assertion using bounded differences.
The oscillator above is symmetric Fock space. Indeed,
\[
 \ket{x}\longmapsto g(x)\bigoplus_{j\ge0}
                 x^{\otimes j}/\sqrt{j!}
\]
preserves the inner products. Each sector is the completed span
of the pure powers, equivalently the space of their Gram kernel
$\ip{x}{y}^j/j!$. The exponential vectors are total by uniqueness
of the power series on each line $z x$, $z\in\C$. The same
argument works after multiplying the $j$th component by a fixed
power of $1+j$, since the factorial still gives absolute convergence
on bounded discs. Let $N$ act by $j$ on the $j$th sector.
This is self-adjoint on $\sum_j j^2\norm{v_j}^2<\infty$,
as is seen by testing the adjoint on each sector. The spectral
projections retain precisely the sectors with indices in the
specified set. Thus its mean on a vector uses one power of $j$.

In a mode basis the occupation vectors $\ket{k}$, $k\in\mathbb N^m$,
satisfy
\[
 \ip{k}{x}=g(x)\prod_{i=1}^m x_i^{k_i}/\sqrt{k_i!}.
\]
Here $\ket{x}$ denotes a coherent vector. For a single mode the
$j$th sector is spanned by the unit power at $1$ multiplied by
$\sqrt{j!}$ in the Gram normalization above. Taking tensor products
of the resulting orthonormal bases proves the formula and
completeness, including the empty product. A unitary change of
one-particle coordinates takes coherent vectors to coherent vectors
by equality of their Gram matrices. In the expansion of the
unnormalized exponential vector at $zx$, the coefficient against
$\ket{k}$ is homogeneous of degree $\sum_i k_i$ in $z$.
Uniqueness of coefficients and totality of pure powers thus put
$\ket{k}$ in precisely that sector. In particular the spectral
mean is the diagonal average of $\sum_i k_i$, also for correlated
mixed inputs, by summation of nonnegative terms.

For the usual position and momentum convention choose the phases
$\ket{k}'=(-\ii)^{|k|}\ket{k}$ with $|k|=\sum_i k_i$.
The coherent coefficients
in this basis replace $x_i$ by $\ii x_i$. Consequently conjugation
$K$ in this basis sends $\ket{x}$ to $\ket{-\bar x}$. Applying
$K\W(-x)K$ to coherent vectors gives
$\W(x)^{\mathrm T}=\W(\bar x)$, which fixes the position axes
and negates the momentum axes.

The occupation basis also proves a converse to the channel formula.
First, coherent diagonal entries determine a trace-class operator
$T$. By translating the integral for $P$, these entries are a
constant times the Fourier transform of $g(x)\tr(T\W(x))$
at an invertible linear change of frequency. For a bounded $B$,
put $D_0=2^{-N}$. This is injective and trace class, since the
sum of the occupation weights factors into $m$ geometric series.
It takes each $\ket{x}$ to a nonzero multiple of $\ket{x/2}$.
Thus the coherent diagonal of $B$ determines that of $D_0BD_0$,
and hence $B$ by density of the range. If a channel sends Gaussian
states to Gaussian states with the prescribed mean and covariance
maps, apply this argument to its adjoint on each $\W(t)$.
The formula holds on coherent diagonal entries by the Gaussian
moments just computed and therefore holds on all inputs.

Write $q=2m$ for the number of axes and set
\[
 D=(1+q)I+4N,\qquad
 A_t=I+\sum_a\frac{2I-\W(te_a)-\W(-te_a)}{t^2}.
\]
The form of $A_t$ is the squared norm plus the sum of squared
first differences divided by $t^2$. On coherent pairs, substitution
of the Weyl law gives the matrix element of $D$ in the limit.
Indeed, for $x,y\in\C^m$ the characteristic between $\ket{x}$ and
$\ket{y}$ at $z$ is their overlap times
$\exp(\ip{x}{z}-\ip{z}{y}-\norm z^2/2)$. Adding the two differences
on each complex coordinate gives the constant $q$ and the term
$4\ip{x}{y}$ times the overlap.

For a coherent unit vector $w$, write
$a=\ip{w}{\W(te_j)w}$. The coefficient at $2t$ is $a^2|a|^2$.
Thus
\[
 \norm{(2I-\W(te_j)-\W(-te_j))w}^2
 =6-8\operatorname{Re}a+2\operatorname{Re}(a^2|a|^2)
 \le 3(2-2\operatorname{Re}a)^2 .
\]
For $a=u+\ii v$, the difference of right and left sides is
$2(1-|a|^2-2(1-u))^2+4(1-|a|^2)(1-u)^2$.
The first differences have bounded squared quotients at zero,
so $A_t w$ is bounded there. By density the weak limit is $Dw$,
also for every finite linear combination $w$ of coherent vectors.

Telescoping into $k$ equal translations gives $A_t\preceq A_{t/k}$
as forms. On the coherent span this bounds $A_t$ by $D$.
The image of this span under $D^{1/2}$ is dense by the power series
argument. Applying the bound to $D^{-1/2}A_tD^{-1/2}$ extends
it to the entire form domain. Conversely, for any $v$, positivity
on $v-w$ gives
\[
 \liminf_{t\downarrow0}\ip{v}{A_t v}\ge
    2\operatorname{Re}\ip{v}{z}-\ip{z}{D^{-1}z},
    \qquad z=Dw.
\]
The right side extends by density to all $z$. Taking $z$ to be
$D$ applied to successive finite sector truncations of $v$ gives
the full spectral sum, possibly infinite. The same conclusion
for a positive trace-class input follows by summing its positive
vector terms, using finite subsums for the lower bound and the
form bound for the upper one. Subtracting $(1+q)f(0)$ and dividing
by four proves the asserted photon test, including divergence
when the mean is infinite.

This also identifies the form domain with finite second moments.
Use a purification $v$ of a state and the amplified Weyls. The
expectation of $A_t$ is $1+\sum_j\norm{a_t(e_j)}^2$. Finiteness
of the number mean bounds each quotient near zero. For
$u\in\operatorname{dom}R(e_j)$, moving the Weyls across the
pairing and differentiating on $u$ therefore bounds
$|\ip{v}{R(e_j)u}|$ by a constant times $\norm u$.
Self-adjointness gives $v\in\operatorname{dom}R(e_j)$. By the
directional addition and scaling rules this holds in all directions.
Conversely the existence of these derivatives gives the finite limit
and the number mean
$\tfrac14\sum_j(V(e_j,e_j)+d(e_j)^2-1)$.

For logical dimension $D$, the sum of the diagonal photon costs
is compared to $DnE$. This is the average cost of
the uniform message or maximally mixed logical input. A missing budget
imposes no moment condition.

In these definitions the tensor product channel is characterized
on simple trace-class tensors by $(T\otimes S)(\rho\otimes\sigma)
=T(\rho)\otimes S(\sigma)$, with $T\otimes S$ acting on the
whole trace class. Existence follows by extending each map by the
identity and composing. Uniqueness follows by testing the adjoint
on pairs of product coherent vectors, which are total. The product
Weyl formula gives exactly this map. We can fix a single ordering
and association of the tensor factors at each length. Inserting or
deleting a zero-mode factor and reassociating give inverse changes
of Weyl variables that preserve the multiplier and permute the axes.
Pull the encoder characteristics back by the input change and pull
observables back by the output change. The two positive parts of
each binary split transform by the same substitutions, and the
energy sum is unchanged.

A block may parenthesize $b\le n$ uses arbitrarily. Filling the remaining
slots with vacuum and tracing out their outputs preserves the errors
and cost, and tensors a fixed state onto Eve's system. Conversely one
may take $b=n$. For each fixed positive tolerance the formal rate
requires $\ln D\ge rn\ln 2$ at every sufficiently large $n$.
Choosing successively smaller tolerances on increasing tails gives
a vanishing-error sequence. Conversely a sequence with limit inferior
at least $r$ meets this condition at every smaller rate. Taking the
supremum therefore gives the capacities of Section~\ref{sec:main}.

\subsection{The finite readout in characteristic functions}\label{app:readout}

The following calculation connects the projection in
Section~\ref{sec:grams} to the matrix test without a choice of
oscillator basis. Work in the normalized receiver variables and write
$x=(x_q,x_p)\in\R^4$. For $a,b\in\R^2$ put
\[
 m_{ab}=(0,b-a),\qquad
 w_{ab}(x)=\exp\bigl(-|x|^2/2-\ii(a+b)\cdot x_q\bigr),\qquad
 D_{ab}(f)=\pi^{-2}\int w_{ab}(x)f(x+m_{ab})\,\ud x .
\]
The functional is the expectation of $\dyad{k_a}{k_b}$.
Indeed the Gaussian Weyl integral at $a=b=0$ is the vacuum
projection. Its matrix element between $\W(u)\vac$ and
$\W(v)\vac$ is $\exp[-(|u|^2+|v|^2)/2]$ by the Weyl law and
the Fourier transform of a Gaussian. These coherent vectors are
total. Translating on the left by $\W(0,-a)$ and on the right by
$\W(0,b)$ gives the formula above.

To prove positivity directly, use the Gram vectors of
\eqref{eq:normal} and set
\[
 B_i(a,b)=\pi^{-2}\int w_{ab}(x)v_i(x+m_{ab})\,\ud x .
\]
Since $\|v_i(x)\|$ is independent of $x$, the integrals converge
absolutely. Their inner products satisfy
\begin{align*}
 \ip{v_i(0)}{B_j(a,b)} &= D_{ab}(f_{ij}),\\
 \ip{B_i(a,b)}{B_j(c,d)} &= \ip{k_a}{k_c}D_{bd}(f_{ij}).
\end{align*}
For the second equality let $h=m_{ca}$ and make the substitutions
$y=z+x-h$, $x=l+(h-z)/2$ in the double integral. The argument of
$f_{ij}$ becomes $z+m_{bd}$. The remaining integrand is
\[
 \exp(-|l|^2+\ii[l,h+z])\,
 \exp(-|h-z|^2/4-\ii(b+d)\cdot z_q).
\]
The $l$ integral is $\pi^2\exp(-|h+z|^2/4)$, giving the assertion.
Fubini applies by the Gaussian majorant before substitution.

Extend the dyads linearly to an orthonormal basis $e_j$ of the chosen
probe span. Write $B_i(A)$ for the vector obtained from a sum of dyads
$A$, and $P$ for the span projection. Taking the Gram of
$B_i(\dyad{k_0}{e_j})$ gives the success block. The residual
vectors $v_i(0)-B_i(P)$ give the failure block, since $P^2=P=P^\dagger$.
Put the two lists in orthogonal summands. This proves positivity and
trace preservation with the flag. Applying the same calculation to
the functions $g_{ab}$ above handles every retained system.
The uniform bound from the two-by-two Gram test and dominated
convergence give continuity.

To evaluate this decoder on the helper, put
$\rho^2=\nu/(\omega+m)$, $\lambda_0=1/(\omega\rho^2)$,
$\Delta=r-s$, and $l_0=-\lambda_0 R\Delta/\kappa$.
In the normalized receiver tests, \eqref{eq:weyl} on the input dyad
with bra label $r$ and ket label $s$ gives
\[
 f_{rs}(x)=K_0\exp\bigl(l_0\cdot x_p-\nu|x|^2/2+
                          \ii(r+s)\cdot x_q\bigr),\qquad
 K_0=\exp(-\lambda_0|\Delta|^2/2).
\]
Indeed the gain on tests is $(\rho x_q,-R x_p/(\kappa\rho))$.
The input shift is $2r/\rho$ and the two input variances are
$\omega,\omega^{-1}$. With $d_0=a-b$ and $h_0=r+s-a-b$, the
two Gaussian integrals give
\[
 D_{ab}(f_{rs})=K_0\left(\frac{2}{\nu+1}\right)^2
 \exp\left(\frac{-|h_0|^2+|l_0|^2-\nu|d_0|^2-2d_0\cdot l_0}
 {2(\nu+1)}\right).
\]
Substitute $2/(\nu+1)=q$, $l_0=(\gamma D-\nu I)\Delta$ and
$(\nu+1)\lambda_0|\Delta|^2-|l_0|^2
=|\Delta|^2+(\nu+1)|(D-zI)\Delta|^2$ from
\eqref{eq:D}. This gives exactly the inner product of the two
vectors in \eqref{eq:contract} for $(r,a)$ and $(s,b)$.
Thus their Gram calculation, including all off-diagonal entries,
is realized by one local decoder on the physical channel.

\subsection{An alternative finite-experiment description}\label{app:finiteexperiments}
We spell out an equivalent finite-alphabet formulation for the
\emph{positivity} problem. This also explains the separation between
the coding theorem and the physical representations.

An elementary main experiment uses orthonormal combinations in a finite
span of the coherent letters of Section~\ref{sec:control} and a finite
controlled Weyl readout. An elementary helper experiment uses a finite
span of the displaced inputs of \eqref{eq:shift} at one finite width
and the projection onto any finite span of real coherent receiver probes
with the discard flag. Allow the product of two experiments or the use
of one arm with the other idle. A finite circuit tensors letters in
disjoint slots and may group any finite number of such tensors.
Arbitrary finite Kraus encoding and decoding before and after the
whole circuit allow inter-slot entanglement. Each letter has a uniform
finite number-form ceiling, so a sum of ceilings bounds every code in
the chosen input space. Requiring a ceiling bound for a positive
construction may lower the rate estimated by that construction.
Conversely, an impossibility even after dropping all ceilings is
sufficient.

\paragraph{Completeness for the sign of the rate.}
For a fixed code length the finite input spans above are dense. For
the helper one may fix $\omega=1$ and use the argument of
Lemma~\ref{lem:density} on the input modes. Receiver projections on
the helper with the flag converge to the identity on finite families of
trace-class operators after reinclusion and replacement of the flag by a
fixed state. Indeed the assertion holds on finite sums of elementary
rank-one operators and extends by trace-norm contraction. The same
argument works with any fixed reference. At the input use trace-preserving
projection and replacement on finite spans, which can be placed inside
the encoder. We do not need these approximations to preserve any energy
budget for an impossibility result.

For the main receiver we record why retaining a coherent control register
suffices. The complementary output of the register channel is a uniform
mixture of Weyl conjugations. For every finite-dimensional signal
subspace $S$ it is possible to make this mixture arbitrarily close to a
constant channel on half of a maximally entangled state on $S$. To see
this, average over a cube of radius $R$ in real phase space. The trace-norm
difference of the averages of two coherent projectors is bounded by the
relative volume of the symmetric difference of the cube and a fixed
translate. It tends to zero as $R\to\infty$. Complex linear combinations
of coherent projectors are trace-norm dense in trace class. In fact a
bounded operator annihilating all of them has zero coherent diagonal.
Multiplying that diagonal by $\exp(|z|^2)$ yields an absolutely locally
convergent power series in $z,\bar z$ with coefficients the number-basis
entries divided by factorial square roots. The real Taylor coefficients
at zero, or equivalently the derivatives in $z,\bar z$, recover every
entry. Trace-class duality and Hahn--Banach give density. The averages
are contractions, so on each matrix unit of $S$ they approach its trace
times the averaged vacuum projector. The latter may depend on $R$.
Finite uniform grids in the chosen cube give the same approximation by
trace-norm continuity for the finite list. There is no limit of a uniform
probability distribution on the whole phase space involved.

By purification fidelity \cite{uhlmann}, near decoupling of the complementary output
from the finite reference permits a local recovery on the retained
register. Purify the product target by the desired maximally entangled
pair and an ancillary purification of the averaged vacuum. The purifying
isometry on the register can be chosen to make the two purifications
arbitrarily close, with unused local ancillas if necessary. For each finite grid the old output on $S$ lies in the span of
finitely many translates of $S$, and the averaged vacuum target has finite
rank. The finite-dimensional purification theorem suffices. Discard the
ancilla. Convergence on the maximally entangled state of a fixed dimension
gives convergence on all its matrix units and hence on that subspace
with a reference. For a fixed physical code first approximate the receiver
input by a finite subspace in trace norm, then choose this recovery for
that subspace. The approximation by a subspace in this estimate is only
a norm comparison on the state. No projection preceding the controlled
Weyls is needed. For finitely many slots take a product of the
approximations and sum their errors by telescoping. On the finite logical
input uniformity follows from its finitely many matrix units. All maps
between the resulting finite systems have finite Kraus representations.

Thus a reliable unrestricted worst-vector code can be approximated at
each fixed length by such finite experiments with the same logical
dimension. Conversely all these experiments are local physical operations.
To see why a reliable sequence of such experiments suffices, choose
one finite experiment with a code of dimension at least two and small
worst-vector error $\epsilon$. Regard the complete encoded and decoded
experiment as a single finite channel with adjoint $\Psi$. Take
$T=\dyad{1}{2}$. On $\ket{2}$, the right-hand side of
\eqref{eq:variance} has expectation at most $1/2$, since
$T^\dagger T+TT^\dagger\preceq I$. The left-hand side has expectation
at least $(1-2\epsilon)^2$ by the four-phase estimate in
Lemma~\ref{lem:cut}. For small enough $\epsilon$ this gives a strict
violation. The selected experiment now has a fixed finite energy
ceiling. Applying the finite coding theorem and padding as before
gives a positive rate at every $E>0$.
Section~\ref{sec:zero} already rules out arbitrary codes in the zero-capacity cases.

\clearpage
\section{Why Gaussian inputs miss the effect}\label{app:obstruction}

For the additive-noise and amplifier examples the input restriction
can be tested without an optimization. In this appendix entropies
use natural logarithms.

\begin{theorem}\label{thm:no}
Take any finite product of Gaussian PPT channels and channels
$\GG_{\tau,y}$ with $y\ge\tau\ge1$. The coherent information of
a Gaussian input is nonincreasing under an increase of its covariance
in positive semidefinite order. In particular it is at most zero,
even for inputs correlated across all factors.
\end{theorem}
\begin{proof}
We work on real test spaces, with commutator form $J(x,y)=
\operatorname{Im}\langle x,y\rangle$. For a covariance $W$
the uncertainty test is $2J(x,y)\le W(x,x)+W(y,y)$.
In particular $W$ is positive definite. Indeed a null vector $x$
would give $J(x,y)=0$ for every $y$ by scaling $x$.

We recall why the symplectic entropy formula holds in this model.
For a nonzero phase space maximize $2J(x,y)$ on the compact ellipsoid
$W(x,x)+W(y,y)=1$. The maximum is positive and is at most one.
Write it as $1/\nu$. The nonnegative quadratic form
$W(x,x)+W(y,y)-2\nu J(x,y)$ vanishes at a maximizing pair, hence so
does its polarization against every pair. Thus
$W(z,x)=\nu J(z,y)$ and $W(z,y)=\nu J(x,z)$.
Rescale both vectors to obtain $J(x,y)=1$. They span a canonical plane
on which $W=\nu I_2$. Its symplectic orthogonal is also
$W$-orthogonal to that plane and has nondegenerate commutator.
Iteration gives Williamson coordinates, with every $\nu_j\ge1$.
The same argument without the uncertainty bound, using any positive
definite metric, supplies canonical coordinates for a nondegenerate
alternating form.

By Appendix~\ref{app:dictionary}, the changes of test coordinates
and linear phases are implemented by unitaries. The centered diagonal
characteristic factors into one-mode thermal states. To see the
single-mode spectrum, in the occupation basis take weights
$(1-p)p^j$ for $p=(\nu-1)/(\nu+1)$, $j\ge0$. The expectation of this
operator in the coherent unit vector at $z$ is
$(1-p)\exp(-(1-p)|z|^2)$ by the exponential series.
This is also the coherent expectation for characteristic
$\exp(-\nu|x|^2/2)$, by the Fourier integral for the vacuum
projector applied after displacement. These expectations determine
the state, since their Fourier transforms give the characteristic
times a nowhere zero Gaussian. Summing the geometric entropy gives
$g((\nu-1)/2)$ in nats, with $g(n)=(n+1)\ln(n+1)-n\ln n$.
This includes $p=0$ by $0\ln0=0$.

For $r$ modes Williamson reduction now gives
\begin{equation}\label{eq:entropy}
 S(W)=r(1-\ln2)+\tfrac12\int_0^1 \ln\det(W+\ii tJ)\,\ud t
\end{equation}
in canonical coordinates. Indeed each plane contributes
$\nu^2-t^2$ to the determinant, and integrating the two logarithms
gives $(\nu+1)\ln(\nu+1)-(\nu-1)\ln(\nu-1)-2$, including at
$\nu=1$. In general coordinates divide the determinant by
$\det J$, since both acquire the same squared change-of-basis
factor. This also proves integrability at the upper endpoint.
The reduction gives a pure covariance below $W$ by replacing every
$\nu$ by one.

Write $M=X\T$ for the test gain, $Y$ for the noise,
$J_B$ for the output commutator and $F=M\T JM$, $D=J_B-F$.
A finite vacuum dilation exists for every rectangular Gaussian
channel here. Factor the positive matrix $Y+\ii D$ as a Gram
matrix of complex vectors. The real-linear column map $Z$ has
$Z\T Z=Y$ and $Z\T J_0 Z=D$, where $J_0$ is the vacuum commutator.
Thus $x\mapsto(Mx,Zx)$ is symplectic. Complete it with canonical
coordinates on the symplectic orthogonal, obtaining complementary
rows $(M_C,Z_C)$. The corresponding unitary, with the original
displacement on the receiver, acts on all inputs. This follows
by evaluating the joint Weyl characteristic with the other input
in vacuum. In particular, for a Gaussian input of covariance $V$ the
two marginals have covariances
\[
 W_S=M_S\T V M_S+Z_S\T Z_S,\qquad S=B,C,\qquad (M_B,Z_B)=(M,Z).
\]
Their entropy difference in that order is the coherent information.

For clarity, this entropy difference is independent of the dilation
and also equals $S(B)-S(BR)$ for any reference purification $R$.
Trace-class states are compact by approximation with finite sums
of dyads, so their positive eigenvalues, counted with multiplicity,
give the entropy. For a pure vector the nonzero spectra of the two
marginals agree. In an eigenbasis of one marginal the columns on
the other side are mutually orthogonal with squared norms the
respective eigenvalues. Their normalized nonzero columns give an
eigenbasis on the support. This applies to $BR$ and $C$.
Changing a dilation leaves $BR$ fixed since the action on a reference
is unique. Changing the purification leaves $C$ fixed for a fixed
dilation. Thus finiteness for the Gaussian dilation suffices for
all these comparisons.

Fix $0<t<1$ and set $a=\sqrt{1-t^2}$. For any real symmetric $H$
and alternating $K$ put
\[
 c_t(H,K;x,y)=H(x,x)+H(y,y)-2tK(x,y).
\]
This is the quadratic form of $H+\ii tK$ on $x+\ii y$.
We need $Y>0$ and the following inequality, additive over factors,
\begin{equation}\label{eq:skew}
  2aF(z,x)\le c_t(Y,J_B;x,y)+c_{-t}(Y,D;z,w).
\end{equation}
For a PPT factor, $Y$ obeys the uncertainty tests for $J_B\pm F$,
hence for $J_B$, giving $Y>0$. Average the tests for $J_B-F$ on
$(x,ty+az)$ and $J_B+F$ on $(x,ty-az)$. This bounds
$2tJ_B(x,y)+2aF(z,x)$ by
$Y(x,x)+t^2Y(y,y)+a^2Y(z,z)$. Apply the $D$ test to $(w,tz)$
and use $Y(y,y)\ge0$ to obtain \eqref{eq:skew}.

For $\GG_{\tau,y}$ we have $F=\tau J_B$ and $Y=yI\succeq\tau I$.
It suffices to use $\tau I$. Write $X_1,Y_1,Z_1,W_1$ for the
norms of the four test vectors. Bound the alternating products by
the products of norms and multiply through by $\tau$. After completing
squares in $Y_1,W_1$ the required inequality is
\[
 2a\tau^2 X_1Z_1\le(\tau^2-t^2)X_1^2+
         (\tau^2-t^2(\tau-1)^2)Z_1^2 .
\]
The first coefficient is positive. The product of the coefficients
minus $a^2\tau^4$ is
$2t^2\tau^2(\tau-1)+t^4(\tau-1)^2\ge0$.

We compare determinants under a rank-one increment $V\mapsto V+rr\T$.
For a physical pair $(W,J_S)$ the form $c_t(W,J_S)$ is positive
definite, since it dominates $(1-t)(W\oplus W)$. The determinant
lemma makes the multiplier at output $S$ equal to one plus
\[
 \max_{x,y}\{2r\T M_S x-c_t(W_S,J_S;x,y)\}.
\]
Indeed, for $H=W_S+\ii tJ_S$ and $b=M_S\T r$, write
$H^{-1}b=x+\ii y$. Completing the square gives the maximum
$b\T x=b^\dagger H^{-1}b$, and
$\det(H+bb\T)=\det H(1+b^\dagger H^{-1}b)$.

For any receiver trial $(x,y)$ solve
\[
 (Y-\ii tD)(z+\ii w)=Fx.
\]
The inverse exists since $Y>0$ and $Y+\ii D\succeq0$.
In the vacuum test space let $I_0$ mean multiplication by $\ii$,
and put
\[
 p=-I_0Zz-tZw,\qquad q=-I_0Zw+tZz .
\]
The two real equations give $J_0(Zu,p)=-F(u,x)$ and
$J_0(Zu,q)=0$ for all $u$. Hence $(Mx,p)$ and $(0,q)$
belong to the symplectic orthogonal and give real and imaginary
parts of a complementary trial. Expanding the vacuum cost gives
\[
 c_t(I,J_0;p,q)=a^2c_{-t}(Y,D;z,w)=a^2F(z,x).
\]
Applying \eqref{eq:skew} with $(az,aw)$ bounds this by
$c_t(Y,J_B;x,y)$. The linear reward is unchanged, while the
input contribution on the complementary side is just $V(Mx,Mx)$.
The receiver pays the additional nonnegative term $V(My,My)$.
Thus the complementary multiplier is at least the receiver multiplier.

Taking logarithms and integrating in \eqref{eq:entropy} proves
monotonicity for this increment. Every positive semidefinite
increment is a finite sum of such terms, and each intervening
covariance is physical. Displacements do not affect the entropies.
At a smaller pure input the two entropies agree by purity of the
joint output, proving the last assertion.
\end{proof}

The restriction $\tau\ge1$ in the second class matters. For pure
loss of transmissivity $0<\tau\le1$ one has $Y=(1-\tau)I$. The receiver
noise cost $c_t(Y,J_B)$ is negative in some directions near $t=1$.
The next appendix gives positive Gaussian examples in that regime.

\section{What can be transmitted through pure loss?}\label{app:loss}
Write $\mathcal L_\eta$ for pure loss of transmissivity
$0<\eta\le1/2$ and $Q_{\rm fin}=\sup_{0<E<\infty}Q_E$.
The general construction gives no practical block length. For pure
loss we can use Gaussian inputs to obtain quantitative bounds.

\subsection{Three finite-energy examples}
Start with $\HH_\kappa$ and then $\mathcal L_\eta$ in the mode order.
For $0<\ell<1$ set $s=\sqrt{1-\ell^2}$ and take the orthonormal basis
\[
 u=\frac{(\ell,-s,\sqrt\ell)\T}{\sqrt{1+\ell}},\quad
 v=\frac{(-1,0,\sqrt\ell)\T}{\sqrt{1+\ell}},\quad w=u\times v.
\]
With $r\ge1$ use a centered Gaussian input of covariance
$\operatorname{diag}(Q,P)$ where
\[
 Q=rI_3+(r^{-1}-r)uu\T,\qquad
 P=rI_3+(r^{-1}-r)vv\T .
\]
In this basis the pairs of variances are $(1/r,r)$, $(r,1/r)$ and
$(r,r)$. The input mixes two squeezed vacua and a thermal mode
passively. The total mean photon number is $r-3/2+1/(2r)$.

For $\eta=1/2$, Smith, Smolin and Yard report about $0.05$ bits of
coherent information at about $60$ photons and over $0.06$ bits
at about $812$ photons per use \cite[p.~3]{ssy}. The following
table gives strict intervals for three particular inputs. Only the
last row uses their helper up to a phase shift. These examples do
not optimize the energy cost.
\begin{center}
\begin{tabular}{@{}cccrl@{}}
\toprule
$\kappa$ & $\ell$ & $r$ & Photons & Coherent information (bits)\\
\midrule
$1/2$ & $3/5$ & 4 & $2.625$ & $(0.05154,0.05156)$\\
$1/2$ & $20/29$ & 8 & $6.5625$ & $(0.09068,0.09069)$\\
$1$ & $7/25$ & 8 & $6.5625$ & $(0.02231,0.02233)$\\
\bottomrule
\end{tabular}
\end{center}

To verify the intervals, pull each output back to unit signal gain.
Write $f=(1-\eta)/\eta$. From \eqref{eq:dilation} and the vacuum
beam splitter, the noises in each quadrature block and the
position--momentum commutator blocks for receiver and complement are
\begin{align*}
 Y_B&=\operatorname{diag}(m,m,f),
 &L_B'&=\operatorname{diag}(\kappa R,1+f),\\
 Y_C&=\operatorname{diag}(1/m,1/m,1/f),
 &L_C'&=\operatorname{diag}((\kappa^2 I_2-\kappa R)/m^2,1+1/f).
\end{align*}
For either pair $(Y,L')$ the three symplectic eigenvalues are the
positive roots, with multiplicities, of
\[
 p(t)=\det\begin{pmatrix}Q+Y&tL'\\ t(L')\T&P+Y\end{pmatrix}.
\]
A diagonal unitary removes the imaginary units in the determinant of
the covariance plus $\ii t$ times the commutator form. The change back
to canonical coordinates contributes a positive constant. The claim
then follows by Williamson diagonalization.

There is also a convenient factorization for the three examples.
Write $aI+bR$ for the first block of $L'$, $k$ for its last entry,
$y,y,F$ for the diagonal entries of $Y$, and put
\[
 S=\begin{pmatrix}-\ell&s&0\\s&\ell&0\\0&0&1\end{pmatrix},\qquad
 c_1=(r^{-1}-r)/(1+\ell),\quad X=r+y,\quad Z=r+F .
\]
Then $S^2=I$, $Su=v$, $S(P+Y)S=Q+Y$ and $SL'S=(L')\T$.
On the two subspaces of vectors $(x,\pm Sx)$ the real matrix in $p$
acts by $Q+Y\pm tL'S$, respectively. Expanding either three by three
determinant gives $p(t)=j(t)j(-t)$ with
\[
\begin{split}
 j(t)={}&[X^2-t^2(a^2+b^2)](Z+tk+c_1\ell)\\
       &+c_1(Z+tk)[X+t(a\ell+bs)] .
\end{split}
\]
For each table row $s$ is rational. At each endpoint $p(t)$ reduces
to $A+Bm$ with $A,B$ rational by $m^2=1+\kappa^2$. For opposite
signs of $A$ and $B$ compare $A^2$ with $B^2(1+\kappa^2)$.

For $f=1$ the rows below give the left endpoints of root intervals
of width $10^{-6}$, in the order of the three examples.
\begin{center}\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
\multicolumn{3}{c}{Receiver}&\multicolumn{3}{c}{Complement}\\
\midrule
1.291076&5.451219&9.707017&1.079816&7.383293&9.009985\\
1.373020&8.539669&16.809506&1.045098&13.408783&15.096738\\
2.449455&2.723598&9.270779&1.133309&7.042351&8.720582\\
\bottomrule
\end{tabular}
\end{center}
The signs at the endpoints are $+,-$ then $-,+$ then $+,-$ on
each side. These intervals exhaust the positive roots of the even
sextic. Scaling the third position and momentum by $1/\sqrt\ell$
preserves signs and leaves entries in $\mathbb Q(\sqrt5)$ for
$\kappa=1/2$ and in $\mathbb Q(\sqrt2)$ for $\kappa=1$.

For each output sum $g((\nu-1)/2)$ over its three roots, with
$g(x)=(x+1)\log_2(x+1)-x\log_2 x$. Subtract the complementary
entropy from the receiver entropy. Use monotonicity of $g$ and
reduce logarithm arguments by powers of two to $1\le x\le2$.
With $z=(x-1)/(x+1)$ sum $2z^j/j$ for odd $1\le j\le47$.
The remainder is between zero and $2z^{49}/[49(1-z^2)]$.
The script \texttt{check\_half\_loss.py} implements these calculations
using only integers and fractions. A second script,
\texttt{canonical\_half\_loss.py}, works directly with the canonical
position and momentum output blocks $Q',P'$. It brackets the roots
of $\det(Q'P'-t^2I)$, bisects each interval and encloses logarithms
using 64 successive square roots and $(u-1)/u\le\ln u\le u-1$.
Its outward rounding uses integer square roots. Both calculations
give the intervals displayed above.
The formal proof uses the reflection
factorization and twelve terms of the same odd-power series. Its
remainder bound $2z^{25}/(1-z^2)$ suffices after the same reduction
by powers of two.

\subsection{A rate for every positive transmissivity}
For $1/2\le\kappa\le1$ we have
\begin{equation}\label{eq:rate}
 Q_{\rm fin}(\HH_\kappa\otimes\mathcal L_\eta)>
 \frac{1}{\ln 2}
 \exp\!\left(-1-\frac1\eta-\frac{\kappa^2(1-\eta^2)}{2\eta}\right).
\end{equation}
This is a lower bound in qubits per product use. The energy needed to
attain it may depend on $\eta$. For the original channel the exponent
is $-1-3/(2\eta)+\eta/2$. At $\kappa=1/2$ it is
$-1-9/(8\eta)+\eta/8$.

\begin{proof}
Take $\ell=1/m$ and replace only the position variance on $w$ by
$r^{-1}+\Lambda$, with $\Lambda>0$ fixed. At $\Lambda=0$ the input
is pure. Increasing only that variance is a positive covariance
increment, so the modulated input remains physical. For each canonical output use the determinant in
\eqref{eq:entropy} divided by $r^3$. Order the test
vectors as $u_q,w_q,v_p,v_q,u_p,w_p$. Divide the last three rows
by $r$. The lower left block tends to zero and the lower right block
to the identity. The limiting determinant is therefore that of the
upper left block
\[
 \begin{pmatrix}
 Y_{uu}&Y_{uw}&tL'_{uv}\\
 Y_{wu}&Y_{ww}+\Lambda&tL'_{wv}\\
 tL'_{uv}&tL'_{wv}&Y_{vv}
 \end{pmatrix},
\]
with subscripts denoting pairings. Divide by $\det(L')^2$ for
canonical coordinates. This follows directly from the commutator
determinant in \eqref{eq:entropy}.

Use the same $y,F,a,b,k$ as above, now at general $\eta$.
At $\ell=1/m$ both outputs obey
\[
 a=1-y\ell,\qquad b^2=y^2(1-\ell^2),\qquad k=1+F .
\]
Set $d=1/\sqrt{1+\ell}$, $A=(y+F\ell)d^2$ and
$G=(y\ell+F)d^2$. For the unmodulated determinant rotate $u,w$
in their plane to $(\sqrt\ell,0,1)\T d$ and $(0,1,0)\T$.
The position block becomes $\operatorname{diag}(G,y)$, the momentum
entry is $A$, and the mixed column is $t(\sqrt\ell G,bd)\T$.
The determinant is $yGA(1-t^2)$, since
$y\ell G+b^2d^2=yA$. The coefficient of $\Lambda$ is the minor
$A^2-t^2[(k-a)\ell-bs]^2d^4$, using the original $u,v$.

Put
\[
 C_*=\frac{m^4}{(m+1)^2\kappa^4},\qquad
 A_0=\frac{1+\eta\kappa^2}{1+\kappa^2},\quad
 B_0=\frac{1-\eta\kappa^2}{1+\kappa^2},\quad
 \zeta=A_0^2-B_0^2=\frac{4\eta\kappa^2}{(1+\kappa^2)^2}.
\]
Substituting $f=(1-\eta)/\eta$ and $s=\kappa/m$, and dividing by
$[(a^2+b^2)k]^2$, gives the two limits
\begin{align*}
 B:\quad &C_*[A_0(1-t^2)+\Lambda(A_0^2-t^2B_0^2)],\\
 C:\quad &C_*[A_0(1-t^2)+\Lambda(1-t^2)] .
\end{align*}
With $x=\Lambda/(A_0+\Lambda)$ the limiting ratio is
\[
 1-x+x\left(A_0^2+\frac{\zeta t^2}{1-t^2}\right),\qquad 0<x<1 .
\]
For $0\le t<1$, each divided determinant $D_r$ satisfies
\[
 (1-t)^3D_r(0)\le D_r(t)\le D_r(0).
\]
Indeed, $D_r(t)/D_r(0)$ is a product of three factors
$1-t^2/\nu_j^2$, with $\nu_j\ge1$. Both values at zero tend to
strictly positive finite limits. A constant plus $3|\ln(1-t)|$
therefore dominates the absolute logarithms for all sufficiently
large $r$, including when an output has a pure mode. The equal
powers of $r$ cancel and dominated convergence applies to the
entropy difference.

Let $\delta=1-A_0^2$ and set
\[
 4z(1-z)=\frac{\zeta x}{1-\delta x},\qquad 0<z<1/2 .
\]
As $x$ increases from zero to one, $z$ increases from zero to
$\eta\kappa^2/(1+\eta\kappa^2)$, since $\eta\kappa^2\le1/2$.
Conversely, putting $h=4z(1-z)$, one may take
$\Lambda=A_0 h/(\zeta-A_0^2 h)$ throughout this open range.
The ratio above is
\[
 \frac{1-(1-2z)^2t^2}{(1-t^2)(1+\delta h/\zeta)} .
\]
By \eqref{eq:entropy} the limit of the coherent information in nats is
\[
 -\tfrac12\ln(1+\delta h/\zeta)
 +\frac{(1-z)\ln(1-z)-z\ln z}{1-2z}.
\]
For the second term integrate the logarithms of
$1\pm(1-2z)t$ and $1\pm t$ separately using the primitive
$u\ln u-u$, extended continuously to zero.

Choose $z=\exp(-2-2\delta/\zeta)$. This lies in the required range.
Indeed,
\[
 2+2\delta/\zeta=1+1/\eta+\kappa^2(1-\eta^2)/(2\eta)
 >\ln(1+4/\eta)\ge\ln(1+1/(\eta\kappa^2)).
\]
For the strict inequality put $u=1/\eta\ge2$. Then
$1+4u\le(3/2)^2(1+u/2)^2<\exp(1+u)$ by
$(u-2)(9u-10)\ge0$ and $\exp(v)>1+v$ for $v>0$.
Now $(1-z)\ln(1-z)>-z$, by applying $\ln v<v-1$ to
$v=1/(1-z)$. The numerator of the fraction in the limit is thus
greater than $z(1+2\delta/\zeta)>0$. Dividing by $1-2z$ only
increases it. Since $\ln(1+\delta h/\zeta)\le 4z\delta/\zeta$,
the limit is strictly greater than $z$.

Choose a finite $r>1$ retaining strictness. The input has
$(3r+3/r+\Lambda-6)/4$ photons on average, and the three entropies
of input, receiver and environment are finite by the Gaussian
entropy formula. Fix a rate $R$ in bits with
\[
 z<R\ln 2<S(B)-S(C).
\]
We show that finite input and receiver spaces suffice at this rate.
One approach uses energy-constrained entropy continuity \cite{winter}
for photon-number cutoffs. Here we choose spectral projections of
the states themselves. We only need a lower bound on the receiver
entropy and an upper bound on the complementary entropy.

\paragraph{Two entropy estimates.}
Write $H(x)=-x\ln x$, $H(0)=0$, and use
$S(M)=\tr H(M)$ also for subnormalized positive matrices.
In finite dimension, $0\le A\le M$ gives
\[
 S(A)\ge -\tr A\ln M
\]
on the support of $M$. One proof integrates the inverse order
$(M+tI)^{-1}\preceq(A+tI)^{-1}$ for $t>0$ in the logarithm
formula and passes to the limit on the support of $A$.
Equivalently, in the two eigenbases use
$\ln(x/y)\le x/y-1$ for positive eigenvalues of $A,M$.
It gives $\tr A(\ln A-\ln M)\le\tr AM^+A-\tr A\le0$,
where $M^+$ is the inverse on the support. The last inequality
uses $(M^+)^{1/2} A(M^+)^{1/2}\preceq I$.
Thus $S(A+D)\le S(A)+S(D)$ for positive $A,D$.
More generally, if $M=\sum_k x_k x_k^*$ is finite dimensional
and the sum converges entrywise, then
\[
 S(M)\le\sum_k H(\norm{x_k}^2).
\]
Apply the trace bound to each summand and sum against the fixed
matrix $\ln M$ on its support. Applying this to the columns of
$\sqrt M$ gives $S(M)\le\sum_j H(M_{jj})$. In particular, on a
fixed finite space the entropy of a positive error of vanishing
trace tends to zero. We will also use
$H(a)+a\le H(b)+b$ for $0\le a\le b\le1$, by differentiation.

\paragraph{Finite input and output.}
Let $p_i,q_j,e_k$ be the eigenvalues of the input, $B$ and $C$,
with eigenvectors $a_i,b_j,c_k$. Use the same dilation $V$ as
above. On the receiver keep a finite set $J$ of the $b_j$,
discard the cross terms and replace the orthogonal complement by
a single orthogonal erasure flag. On input restrict to a finite
set $I$ of the $a_i$ with $p_i>0$. For now use the unnormalized
weights $p_i$, $i\in I$, of total mass $\mu$.
The resulting receiver matrix $B_{IJ}$ is bounded above by
the compressed full output
\[
 D_J=\operatorname{diag}\big((q_j)_{j\in J},1-\textstyle\sum_{j\in J}q_j\big)
\]
because the compression is positive. Thus
\[
 S(B_{IJ})\ge\sum_{j\in J} H(q_j)-S(D_J-B_{IJ}).
\]
For fixed $J$ the error has trace $1-\mu$.

Let $P_J$ project onto the retained output span and put
$f_i=p_i\norm{[(\mathbf{1}-P_J)\otimes \mathbf{1}]V a_i}^2$, writing the receiver
factor first. For the finite channel's complementary matrix
$C_{IJ}$ we claim
\[
 S(C_{IJ})\le S(C)+(1-\mu)+\sum_{i\in I}\big[H(f_i)+f_i\big].
\]
Indeed take any finite Kraus realization of the compressed channel,
obtained by factoring its finite Choi matrix. Multiply the
columns for $a_i$ by $\sqrt{p_i}$. The complementary matrix is the
sum of two positive matrices from the retained rows and the
erasure row. The erasure contribution is a sum of rank-one
matrices with traces $f_i$. The retained contribution has the
same nonzero spectrum as the Gram matrix of
\[
 v_{ij}=\sqrt{p_i}\,(\bra{b_j}\otimes \mathbf{1})V a_i,\qquad
 i\in I,\ j\in J ,
\]
since its column Gram entries are precisely the weighted Choi
entries. Expand that Gram matrix in the $c_k$ basis. Its rank-one
summands have traces
$d_k=\sum_{i\in I,j\in J}|\langle c_k,v_{ij}\rangle|^2\le e_k$,
by summing over all $i,j$ for the original environment state.
Their sum is $\mu-\sum_{i\in I}f_i$. The claimed bound follows from
subadditivity and $H(d_k)\le H(e_k)+e_k-d_k$.

For each $i$, $f_i\to0$ as $J$ increases and
$H(f_i)+f_i\le H(p_i)+p_i$. The latter series converges. Thus the
last sum is small uniformly in $I$ once $J$ is large. First choose
$J$ large enough to control this sum and the missing receiver
entropy. Then take $\mu$ sufficiently close to one. The bounds
give $S(B_{IJ})-S(C_{IJ})>R\ln2$. Dividing the input by $\mu$
divides the entropy difference by $\mu$, since the terms in
$\ln\mu$ cancel. Hence the normalized finite input still suffices.

Every chosen $a_i$ has finite mean photon number, since the total
mean is finite and $p_i>0$. Their finite span lies in the form
domain of the number operator, with all cross terms defined by
polarization. The form restricted to that span has a finite upper
bound $E>0$ on unit vectors. Apply the finite-channel coding theorem
\cite{devetak} at $R$. For block length $n$, embed the $n$ input
letters in the same span and apply the receiver compression to
each of the $n$ output letters before decoding. The resulting
energy ceiling is $nE$ and the finite channel is realized exactly.
The finite codes can have maximum error on pure states tending to zero,
so their entanglement error also tends to zero by Section~\ref{sec:finite}.
This proves
$Q_{\rm fin}\ge R>z/\ln2$ as required.
\end{proof}

\section{Scope of the formal proofs}\label{app:lean}

\paragraph{Availability.}
The GaussianActivation v1.1.0 supplement to this revision
contains the Lean sources, a theorem correspondence table, the
verification report and the arithmetic scripts. It extends the
\href{https://github.com/lucashuff/dscdl-quantum/releases/tag/GaussianActivation-v1.0.0}{original v1.0.0 certificate}.
The proofs were
checked with Lean~4.35.0 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}}.
Across the audited declarations the only axioms reported were
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Operational theorems.}
In the characteristic model of Appendix~\ref{app:dictionary},
\texttt{GaussianActivation.Boson} contains the equivalences of
Theorems~\ref{thm:fixed} and~\ref{thm:private} for each physical
finite-mode partner and $E>0$. The declaration
\texttt{universal\_all\_kappa} treats every $\kappa>0$ and
\texttt{universal\_smith\_smolin\_yard} treats \cite[Eq.~(1)]{ssy}.
The phase in \texttt{same\_budget\_product} preserves rates and cost
in both directions. The stronger statements \texttt{universal\_uniform}
and \texttt{ssy\_uniform} guarantee fidelity and cost on every
unit vector of the code.

The zero-rate proofs allow unrestricted energy.
The transpose extension gives \texttt{ppt\_private\_zero}.
The formal results include the Weyl representation theorem
\texttt{matrix\_bochner}, minimal dilation and
\texttt{Twin.minimal\_simulator}. The private converse also follows
directly from binary branches.
The declarations \texttt{superactivation\_strip} and \texttt{ssy\_strip}
prove Corollary~\ref{cor:zoo}. The sources cover both Zoo tests,
the suprema over finite budgets, \texttt{minimum\_size} via the
covariance split, and \cite[Eq.~(A.6)]{lim} via
\texttt{GaussianActivation.Lim.identification}.

\paragraph{From finite matrices to a code.}
The construction uses the bounded seed of Section~\ref{sec:control},
symmetrized words, the readout of Appendix~\ref{app:readout} with its
flag, the cancellation of Section~\ref{sec:filter} and the full
input number form, including off-diagonal entries. Explicit finite
readouts replace the general cutoff of Lemma~\ref{lem:cut}, the
unbounded calculation in Section~\ref{sec:seed} and the alternative
reduction of Appendix~\ref{app:finiteexperiments}.

For a normalized finite Kraus family,
\texttt{Variance.Transmission.capacity\_iff} proves the variance
criterion \cite{goel}. Positive capacity is equivalent to failure of
\eqref{eq:variance} at some positive finite tensor power. We test
one copy of the constructed finite channel. The checked coding
argument then uses arbitrarily many copies of this block.

\paragraph{One-way secret key.}
In \texttt{GaussianActivation.OneWay}, \texttt{gaussianPPT\_iff}
identifies the two Gaussian state tests with the covariance conditions.
For necessity remove the means and diagonal factors in \eqref{eq:normal}
by congruence. On $0,\sqrt{s}\,x,\sqrt{s}\,y$ test the remaining
exponential kernel with coefficients $-1-\ii,1,\ii$. Its value vanishes
at zero, so its right derivative is nonnegative. This gives the
uncertainty test on $x+\ii y$, for either commutator. For sufficiency,
project the receiver's Gram vectors onto the complex span of the
sender's vectors. Their projected Gram matrix is $D$. The same
linear combinations of the sender's vectors cancel the projections
in both tests, giving $G_\pm\succeq0$ even for singular $H$. The
formal proof uses \eqref{eq:joint} to construct the Gaussian extension.
It simulates this extension from any purifying representation by
identifying the cyclic spaces for $AB$ and completing the map on
the unused part.

The formal argument handles the public variable directly. The
receiver Weyls and their reflected simulations commute with
Alice's Weyls and have equal mixed expectations against them. The
Weyl law gives equal matrix elements on the closed span of $\W_A(x)v$.
Thus every readout gives the same probabilities there at each $t$.
Let $Z$ project onto the orthogonal complement. The difference $F$ of
the real quadratic forms vanishes on this span, satisfies
$|F(w)|\le c\norm{w}^2$ uniformly
in the classical labels and, for $z=Zw$ and $r\ge0$, obeys
\[
 (1+r)F(w)=F(w+rz)-(r^2+r)F(z)
 \le 2c\norm{w}^2+c(3r^2+r)\norm{Zw}^2.
\]
The register expectation of $Z$ is zero since $Zv=0$. Applying the
expectation, letting $r$ grow and repeating with $-F$ gives equality
for every register, even after restricting to a key and a measurable
transcript event. This is \texttt{Extends.register\_simulation}.

In the \texttt{GaussianPPT} namespace, \texttt{extension},
\texttt{finite\_block}, \texttt{eventually\_one} and
\texttt{one\_way\_zero} give the block extensions, error inequality,
eventual singleton alphabet and zero rates in both directions.

\paragraph{Oscillator interpretation.}
The library \texttt{GaussianActivationFull} adds proofs of the
operator identifications of Appendix~\ref{app:dictionary}.
Within \texttt{GaussianActivation.Oscillator}, the declarations
\texttt{stone\_von\_neumann} and \texttt{operator\_bochner} treat
multiplicity and the matrix test. The quadrature proofs identify
the self-adjoint generators and second moments, and the number
operator has the occupation spectrum. The characteristic test
for finite mean energy is equivalent to the spectral test.
The channel and instrument proofs treat normal operations, arbitrary
references, complementary outputs, effects and trace distance.
The entanglement-breaking test \cite{holevo} is proved in both
directions.

The namespace \texttt{Parallel} uses trace-class channels on fixed
tensor powers. Its \texttt{capacity\_eq} gives equality with the
characteristic capacities. The theorem
\texttt{Quadrature.operator\_criterion} uses the prescribed action
on Gaussian states and tests complete positivity after ordinary
output transposition. The state results
\texttt{physical\_finite\_block} and \texttt{physical\_one\_way\_zero}
include the reduction of local instruments with a measurable
public transcript and the identification of the full variational
secrecy test with the integrated trace distance. The proof of
\texttt{Outcomes.unique\_statistics} shows that the choice of
conditional densities does not change either error.

\paragraph{Noise and Gaussian inputs.}
The declaration \texttt{Parallel.added\_noise} gives the
fixed-partner sensitivity statement of Section~\ref{sec:last}.
In \texttt{GaussianActivation.GaussianInputs}, \texttt{finite\_product}
proves Theorem~\ref{thm:no}, including every finite block length.
The proof compares the two determinant multipliers for each
rank-one increment. Both entropy terms are spectral entropies of
the physical outputs. The result \texttt{GaussianInputs.zoo}
gives this obstruction together with the two positive capacities
for the additive-noise and amplifier products, for both choices
of the helper.

\paragraph{Pure loss.}
In \texttt{GaussianActivation.Loss}, the declarations
\texttt{half\_loss\_first}, \texttt{half\_loss\_second} and
\texttt{half\_loss\_original} check the three rows, including
the photon costs and the open information intervals. The theorem
\texttt{half\_loss\_operators} gives the same rows on the tensor
channel with the input moments specified by quadratures.
The theorem \texttt{Parallel.quantitative\_loss} proves
\eqref{eq:rate}. The finite spectral compression uses the
entropy estimates in Appendix~\ref{app:loss} and the direct
coding theorem at a specified rate. The two scripts for the
examples and the separate script for the phase, block transformations,
shift, exponents and strict margin are independent checks.
Their output is not an input to the Lean proofs.

\subsection*{Author contributions and AI use}
Lucas Huff directed the research. OpenAI models, including GPT-6.3 Astra,
were used in mathematical discovery, proof development, Lean
formalization, computational verification and manuscript preparation.
The accompanying verification report specifies the scope of the
machine-checked results.
I take full responsibility for the materials, results, and verification
of this manuscript.

\clearpage
\phantomsection

\end{document}